\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\input{glyphtounicode}
\usepackage[utf8]{inputenc}
\usepackage{amssymb}
\usepackage[hmargin=1.1in,vmargin=1in]{geometry}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\newcommand{\E}{\mathbb E}
\newcommand{\bin}{\operatorname{bin}}
\newcommand{\cH}{\mathcal H}
\newcommand{\cG}{\mathcal G}
\newcommand{\cP}{\mathcal P}
\newcommand{\cE}{\mathcal E}
\newcommand{\cC}{\mathcal C}
\newcommand{\cB}{\mathcal B}
\newcommand{\cK}{\mathcal K}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\curl}{\operatorname{curl}}

\title[A lattice electron model with a charge gap]{A lattice electron model with a charge gap\\ that expels weak magnetic fields}
\author{Chris Ozols}
\date{January 3, 2027}

\begin{document}

\begin{abstract}
We give an explicit lattice model of electrons that pushes out a weak magnetic field at temperature zero although every fixed change of its charge costs energy. The Hamiltonian on the cubic lattice has finite range, terms of norm at most one and all symmetries of the lattice. It conserves the number of electrons and moves them between sites only as nearest-neighbor pairs, with the usual magnetic phase. It needs $2.88\cdot10^{19}$ orbitals per site, so this is an existence proof. At chemical potential zero and for every static classical vector potential the ground state is unique. Every change of the electron number costs at least one unit of energy on a lattice ball of radius $R\ge5$, and so does every change that is not a multiple of $2L$ on the periodic cube of side $L\ge4$. Let the ball lie in vacuum in a uniform applied field, and minimize the electronic energy plus $g/2$ times the sum, over all squares of the lattice, of the squared difference between flux and applied flux, where $g>0$. If every component of the applied field is at most $\min\{1/(1200\pi g),1/600\}$ in absolute value, then at every minimum the mean squared flux inside is at most a constant over $R$. On the periodic cube the equilibrium field is exactly zero if the same holds with $\min\{1/(800\pi g),1/400\}$. Now put the electrons on this cube into a static transverse wave of the vector potential. If the wave is long enough, the second derivative of the ground energy per volume at amplitude zero is at least a positive constant that depends neither on the wave nor on $L$. So its lower limit is positive if first the amplitude goes to zero, then the cube grows, and then the wave gets longer. Whether the limit exists is open. The theorems have been proved in Lean~4. The question and the proofs were found by AI systems, see Section~\ref{sec:provenance}.
\end{abstract}

\maketitle
\enlargethispage{4pt}

\section{Introduction}

\subsection*{Question and answer}
Can a material push out a magnetic field even though adding or removing any fixed number of electrons always costs energy? We give a lattice model of electrons that does this, at temperature zero and chemical potential zero and for a static classical field. In infinite vacuum, a ball of radius $R$ keeps out a uniform applied field below an explicit strength: the mean of $B^2$ inside is at most $\mathrm{const}/R$ at every minimum of the total energy (Theorem~\ref{thm:ball} and Corollary~\ref{cor:bulk}). On a periodic cube the field is exactly zero if the applied field is weak enough (Theorem~\ref{thm:periodic}). On the ball every change of the number of electrons costs at least one unit of energy, which is also the bound for the norm of the local terms. On the periodic cube of side $L$ we prove this for all changes that are not multiples of $2L$. It remains true if the field may readjust. The model has $2.88\cdot10^{19}$ orbitals per site, and its terms act on about $10^{18}$ orbitals at once. It shows that the combination is possible and is not a proposal for a material. For a layered phase, a similar combination was argued for in 2021, without a proof, by Sullivan, Dua and Cheng~\cite{SDC21}.

There is a second usual test. Put the electrons into a fixed static vector potential in the form of a transverse wave, and take the second derivative of the ground energy per volume with respect to the amplitude, at amplitude zero. If it has a positive limit as first the sample grows and then the wave gets longer, a material at temperature zero passes the static criterion for a superconductor of Scalapino, White and Zhang~\cite{SWZ93}, see~\cite[Section~5]{Sca17}. On periodic cubes we prove the corresponding lower bound for our model: for all long waves the second derivative is at least a positive constant that does not depend on the size of the cube or on the length, direction and polarization of the wave (Theorem~\ref{thm:response}). So its lower limit is positive in this order of limits, while every fixed change of the charge costs at least one unit in all large cubes (Corollary~\ref{cor:limits}). Whether the limit exists is open. This test is different from the first one. The flux of a weak wave through a whole layer of squares is zero. The first result rests on a price for net flux, so it says nothing about such a wave, and the second test needs its own proof.

\subsection*{Why ask}
In a superconductor of the usual kind, electrons can enter in pairs at a cost that vanishes as the sample grows. A ground state is commonly taken to be insulating if the cost of adding and removing charge, its charge gap, is positive and of order one (see~\cite{TW21}). Tasaki and Watanabe~\cite{TW21} consider, among others, lattice fermions with bounded terms of finite range. They proved that, under their hypotheses, long-range order of sums of uniformly bounded local even operators with a fixed nonzero charge forces the gap for this charge to vanish as the sample grows. Their gap for the charge $q$ is $E(N+q)+E(N-q)-2E(N)$, where $E(n)$ is the lowest energy with $n$ electrons. In our model adding and removing $q\ne0$ electrons cost at least one unit each, on the periodic cube as soon as $2L>|q|$, so this gap is at least two. So a gap for every fixed charge excludes this kind of order. But this order is a standard explanation for the expulsion of a magnetic field, see~\cite{PWG96} for lattice electrons. One could therefore expect that a material with such a gap lets the field in. The example shows that this does not follow. We do not call the model a superconductor without saying what is meant: we prove the expulsion of a weak static field and a positive lower bound for the static response to long transverse waves, both at temperature zero. We prove nothing about resistance or about positive temperature.

\subsection*{What was known}
The closest earlier work is~\cite{SDC21}. Sullivan, Dua and Cheng describe a layered phase in which all local charged excitations are gapped, the charge of each layer is conserved, and the condensed object carries a charge that grows with the number of layers. They argue by field theory, without a proof, that it has a superconducting response within the layers, while it is insulating across them. Our model uses the same mechanism for the charge, with copies in all directions. Landry and Li~\cite{LL25} propose an effective theory of a state with full magnetic screening and zero conductivity, and a lattice model for it, which consists of Josephson-coupled grains with an auxiliary field on the links. They expand this model to quadratic order and do not give a proof. Erten, Chang, Coleman and Tsvelik~\cite{ECCT17} argue from an effective theory that an insulating state of SmB$_6$ expels fields of about one gauss. Petrescu and Le~Hur~\cite{PL13} describe a Mott insulator of two species of bosons with gapped total density, in which the relative density carries Meissner currents. Bru and de Siqueira Pedra~\cite{BP13} proved that the field vanishes in the bulk of an electron model at low positive temperature, with the field determined self-consistently. Their pairing term couples all pairs of sites with equal strength, and there is a condensate of pairs.

Three recent preprints prove positive lower bounds for the static response to a potential that points along a lattice axis and varies only in the directions perpendicular to it. Goel~\cite[Theorems~1.1 and~1.3]{Goe26} does this for weakly coupled Hubbard cells with on-site repulsion, at low temperature in three dimensions, and for the ground state with a weak field that selects the phase of the pairs and is removed after the sample has become infinite. D'Ambrosio~\cite[Theorems~1 and~2]{DAm26} proves that condensation implies such a bound in the Bose--Hubbard model with on-site repulsion. Misaki~\cite[Theorems~2.3 and~2.4]{Mis26} proves it for certain half-filled Hubbard--Holstein models, together with energy gaps for odd electron numbers and for the states with an even number that are orthogonal to all spin singlets, but not for adding a singlet pair. The models of Goel and Misaki have long-range order of electron pairs, and D'Ambrosio assumes a condensate. We did not find the combination proved here in any of the works named so far.

Several steps of the proof are known in other settings. Lattice gauge theories with finite-dimensional spaces on the bonds are the quantum link models, see Chandrasekharan and Wiese~\cite{CW97}. That the flux of a conserved flow is the same through parallel sections is used for electric flux by Hermele, Fisher and Balents~\cite[Section IV.B]{HFB04}. In four-dimensional $U(1)$ lattice gauge theory, Guth~\cite{Gut80} and Fr\"ohlich and Spencer~\cite{FS82} proved that charges are not confined at weak coupling. Cirigliano and Paffuti~\cite{CP99} expand this theory in loops of magnetic monopoles and bound the weight of the loops. At weak coupling they obtain a bound for the correlation of two monopoles that is exponentially small in the distance times the magnetic charge. The defects in Section~\ref{sec:count} play the role of these monopoles, and comparing the cost of defects with their number is a standard method.

The proof for long waves also has known parts. Pollock and Ceperley~\cite{PC87} compute the superfluid density of a Bose liquid from the distribution of winding numbers in a path integral, and in a similar way we bound our second derivative from below by means of the variance of a sum over histories. Lower bounds for a variance by comparison with a shifted distribution go back to Hammersley~\cite{Ham50} and, independently, to Chapman and Robbins~\cite{CR51}. Mi{\l}o\'s and Peled~\cite{MP15}, who adapt an algorithm of Richthammer, prove a lower bound for the variance of random surfaces with hard constraints. They compare the weight of a surface with the geometric mean of the weights of two surfaces that are shifted in opposite directions, and their shift is adapted to the connected sets of edges with nearly extreme slope. Sections~\ref{sec:marks} and~\ref{sec:shift} follow the same plan for integer currents in space and auxiliary time. For integer-valued surfaces in two dimensions such lower bounds are due to Fr\"ohlich and Spencer, see~\cite[Theorem~1.1]{KP17}.

\subsection*{Idea of the proof}
Every bond carries an integer, which we read as a current. In one direction the integers count electron pairs, in the other two they count nothing physical.

\emph{Charge.} Violating the conservation of the current at a site costs one unit of energy. If the current is conserved, then the same amount flows through all parallel layers. So the number of extra pairs is $L$ times the current through one layer on a periodic cube, and it is zero if the current cannot leave the sample. All other charges cost at least one unit.

\emph{Flux.} Pairs still move, because one unit of current may circulate around a square. Magnetic flux makes the phases of these moves disagree around elementary cubes. We compute the ground energy from histories in an auxiliary time. Since pairs carry two charges, the flux through a square acts on the electrons only modulo~$\pi$, and the part that is lost by this reduction is controlled by $\sum B^2$. If the remaining net flux exceeds what the boundary can account for, then at every time there are defects in the cubes. These are integers, and their sum is not zero. Connected lines of defects that neither start at the initial time nor meet the surface add zero to this sum. So at every time it comes from the other lines. Every step of such a line costs more than the logarithm of the number of its continuations. For this we compare with the exact energy at zero field, so there is no error proportional to the volume. The result is the price of flux
\[
\sum_i|\text{net flux in direction }i|\le400\pi\cdot(\text{rise of the electronic energy})+100\sum B^2+\text{surface term}.
\]

\emph{Field.} On the periodic cube, letting in flux gains at most $g\sum_iH_i\cdot(\text{net flux})$. For weak $H$ this is less than its price. For the ball we do this comparison with the explicit field that bends around it. There the gain has an additional factor $\frac32$ and an error of the order of the surface.

\emph{Long waves.} Now the histories are lists of integer moves. A history collects a phase. A lower bound for the variance of this phase per unit of auxiliary time, as this time tends to infinity, is a lower bound for the second derivative of the energy. We want to shift the numbers of moves a little along a conserved current that follows the wave. This changes the collected phase by an amount proportional to volume times time. If it changes the weights only to second order, then the variance is at least of the order of volume times time. Two things stand in the way. The numbers are integers, so we first add random fractions, in a way that respects the conservation law. For a long wave this hardly changes the variance. And at some places the weights are too irregular for a shift. We mark these places and do not shift there. They are rare, also jointly, so the connected sets of marked places are small, and the current can be led around them through space and auxiliary time.

Version 1 of this paper contained Theorems~\ref{thm:periodic} and~\ref{thm:ball} and Corollary~\ref{cor:bulk}. This version adds Theorem~\ref{thm:response}, Corollary~\ref{cor:limits} and their proofs in Sections~\ref{sec:waves}--\ref{sec:shift}.

\section{The model}\label{sec:model}

\subsection*{Lattice and potential}
Let $\Lambda$ be $\Z^3$ or the periodic cube $(\Z/L\Z)^3$ with $L\ge4$, with unit steps $d_1,d_2,d_3$. Indices of axes are read modulo~$3$. A \emph{potential} is a function $A\colon\Lambda\times\{1,2,3\}\to\R$, where $A_i(x)$ belongs to the bond from $x$ to $x+d_i$. For signed steps we write
\[
A(x,d_i)=A_i(x),\qquad A(x,-d_i)=-A_i(x-d_i).
\]
The square $[x;i]$ has the vertices $x$, $x+d_{i+1}$, $x+d_{i+2}$, $x+d_{i+1}+d_{i+2}$, and
\[
(\curl A)_i(x)=A_{i+1}(x)+A_{i+2}(x+d_{i+1})-A_{i+1}(x+d_{i+2})-A_{i+2}(x).
\]
The sample is a finite set $U\subset\Lambda$. A \emph{face} of $U$ is a square whose four vertices are in $U$.

\subsection*{Registers}
A \emph{frame} is a triple $f=(f_1,f_2,f_3)$ of steps $f_i=\pm d_{\pi(i)}$, where $\pi$ is a permutation of the axes. There are $3!\cdot2^3=48$ frames. Let
\[
Q=10^{17},\qquad I=\{-Q,-Q+1,\dots,Q-1\}.
\]
For every site $x\in U$, frame $f$ and $i\in\{1,2,3\}$ there is a \emph{register} $(x,f,i)$. It consists of $2Q$ orbitals with the numbers $0,\dots,2Q-1$, each of which can hold an electron of either spin. So there are $48\cdot3\cdot2Q=2.88\cdot10^{19}$ orbitals per site. The Hilbert space is the full Fock space of all these orbitals. A register can store an integer $n\in I$, its \emph{label}, in the following way:
\begin{itemize}
\item if $i=1$ or $i=2$, one pair of electrons is in orbital $Q+n$ and the other orbitals are empty;
\item if $i=3$, the orbitals $0,\dots,Q+n-1$ hold a pair each and the others are empty.
\end{itemize}
All other states of a register are called \emph{invalid}. A valid register holds $2$ electrons if $i\ne3$ and $2(Q+n)$ electrons if $i=3$. So only the third register carries a variable charge. The first two are \emph{neutral}: their labels change when a pair moves from one orbital to another on the same site.

We think of the label of $(x,f,i)$ as a current on the bond from $x$ to $x+f_i$. A register is \emph{used} if this bond is an edge of a face of $U$.

\subsection*{The Hamiltonian}
Let
\[
\kappa(n)=\tfrac12\bigl(1+\cos(\pi n/Q)\bigr),\qquad n\in I .
\]
Then $0\le\kappa\le1$, $\kappa(0)=1$ and $\kappa(-Q)=0$. For a register $r$ and $s\in\Z$ let $Y_r^s$ be the operator that replaces the label $n$ of $r$ by $n+s$ with the factor $\kappa(n)\kappa(n+s)$ if $n+s\in I$, and that is zero on all other states of $r$. In terms of electrons, $Y_r^s$ is a sum of products of the operators $c^*_\uparrow c^*_\downarrow$, their adjoints, and projections to empty or doubly occupied orbitals. These are even, so the operators of different registers commute. If the two spins of every orbital are neighbors in the order of the modes, then there are no signs in the occupation basis.

The Hamiltonian $\cH_U(A)$ is the sum of the following terms, over all $x\in U$, all frames $f$ and all $i\in\{1,2,3\}$.
\begin{itemize}
\item[(H1)] \emph{Validity.} The projection to the states in which $(x,f,i)$ is invalid.
\item[(H2)] \emph{Pinning.} If $(x,f,i)$ is not used, the projection to the states in which it has a label $n\ne0$.
\item[(H3)] \emph{Conservation.} One term for every $x$ and $f$: the projection to the states with
\[
\sum_{i=1}^3\bigl(n(x,f,i)-n(x-f_i,f,i)\bigr)\ne0 .
\]
Here $n(r)$ is the label of $r$, and registers that are absent, not used or invalid count as $0$.
\item[(H4)] \emph{Squares.} Let $j=i+1$ and $k=i+2$. If $x$, $x+f_j$, $x+f_k$ and $x+f_j+f_k$ are in $U$, the term
\[
-\Bigl(\tfrac{51}{100}W^0+\tfrac{49}{200}\bigl(e^{i\alpha}W^1+e^{-i\alpha}W^{-1}\bigr)\Bigr),\quad
W^s=Y^s_{(x,f,j)}\,Y^s_{(x+f_j,f,k)}\,Y^{-s}_{(x+f_k,f,j)}\,Y^{-s}_{(x,f,k)},
\]
with the phase
\begin{equation}\label{eq:phase}
\alpha=2A(x,f_2)\ \text{ if }i=1,\qquad \alpha=-2A(x,f_1)\ \text{ if }i=2,\qquad\alpha=0\ \text{ if }i=3 .
\end{equation}
\end{itemize}
The energy unit is the coefficient of the penalties (H1)--(H3). Lattice spacing, charge of the electron and $\hbar$ are $1$. The chemical potential is $0$, that is, no term proportional to the number of electrons is added and all numbers of electrons compete.

The move $W^1$ sends one unit of current around the square. If $i=3$, this only rearranges pairs inside the four sites. If $i=1$, the label of $(x+f_2,f,3)$ increases by one and the label of $(x,f,3)$ decreases by one. So a pair moves from $x$ to $x+f_2$, and $e^{i\alpha}$ is the phase of a charge~$2$ on this way. The case $i=2$ is similar. The potential enters nowhere else. Only one of the three currents is charged for two reasons. A conserved current then allows extra pairs only in multiples of $L$ (Section~\ref{sec:charge}), and the phases~\eqref{eq:phase} around a cube add up to twice the flux through one of its faces (Section~\ref{sec:price}). The $48$ frames do not interact. They are there to make the model symmetric.

A square term acts on four registers, that is, on $8\cdot10^{17}$ orbitals at once, and a term (H3) on up to six. So the terms have a short range in space but act in a very large space of orbitals.

\begin{proposition}[The model]\label{prop:model}
Let $U\subset\Lambda$ be finite and let $A$ be a potential.
\begin{enumerate}
\item[(a)] Every term of $\cH_U(A)$ is self-adjoint, has norm at most $1$, commutes with the number of electrons, and acts only on registers of one frame at the vertices of one square or at one site and its nearest neighbors. Its diagonal entries in the occupation basis do not depend on~$A$.
\item[(b)] Let $\xi\ne\xi'$ be states of the occupation basis and let $t$ be a term. Then the entry $\ip\xi{t\,\xi'}$ is zero for all $A$, or $t$ is a square term, the entry is nonzero for all $A$, and every orbital in which $\xi$ and $\xi'$ differ is empty in one of them and doubly occupied in the other. In the second case, either $\xi$ and $\xi'$ have the same number of electrons at every site and the entry does not depend on $A$, or there is an edge of the square from a site $y$ to $y+u$ such that $\xi$ has two electrons fewer than $\xi'$ at $y$, two more at $y+u$ and equally many at every other site, and the entry is $e^{2iA(y,u)}$ times its value for $A=0$.
\item[(c)] Every square term has nonzero entries as in {\rm(b)}.
\item[(d)] Let $\gamma\colon\Lambda\to\Lambda$ be a bijection with $\gamma(x+d_i)=\gamma(x)+\gamma_0d_i$, where $\gamma_0$ permutes the steps $\pm d_1,\pm d_2,\pm d_3$ as a signed permutation of the axes. Let $(\gamma A)(\gamma x,\gamma_0u)=A(x,u)$. Then the relabeling $(x,f,i)\mapsto(\gamma x,\gamma_0f,i)$ of the registers carries every term of $\cH_U(A)$ to the corresponding term of $\cH_{\gamma U}(\gamma A)$.
\end{enumerate}
\end{proposition}

\begin{proof}
The operator $Y^s_r$ maps every basis state to a multiple of a basis state, different ones to multiples of different ones, with factors in $[0,1]$. So its norm is at most $1$, and $(Y_r^s)^*=Y_r^{-s}$. The four registers in (H4) are different and their operators commute. So $(W^s)^*=W^{-s}$, $\|W^s\|\le1$, and the square term is self-adjoint with norm at most $\frac{51}{100}+2\cdot\frac{49}{200}=1$. The penalties are diagonal projections. The supports can be read off.

The operator $W^0$ is diagonal. For $\xi\ne\xi'$ at most one of $W^1$ and $W^{-1}$ contributes to the entry, since the change of the label of $(x,f,i+1)$ determines $s$. If it contributes, the entry is $-\frac{49}{200}e^{is\alpha}$ times eight factors $\kappa>0$. The numbers of electrons change only in the third registers; in the other registers a pair moves to another orbital of the same site. For $i=3$ there is none among the four, and $\alpha=0$. For $i=1$ the number increases by $2s$ at $x+f_2$ and decreases by $2s$ at $x$. So for $s=1$ a pair moves from $y=x$ by $u=f_2$, and $e^{i\alpha}=e^{2iA(y,u)}$. For $s=-1$ it moves from $y=x+f_2$ by $u=-f_2$, and $e^{-i\alpha}=e^{-2iA(x,f_2)}=e^{2iA(y,u)}$. For $i=2$ the number increases by $2s$ at $x$ and decreases by $2s$ at $x+f_1$. So for $s=1$ a pair moves from $y=x+f_1$ by $u=-f_1$, and $e^{i\alpha}=e^{-2iA(x,f_1)}=e^{2iA(y,u)}$, and similarly for $s=-1$. This proves (a) and (b). For (c) let all labels of $\xi'$ be $0$ and let $s=1$. The factors are $\kappa(0)=1$ and $\kappa(\pm1)>0$. Finally, the terms refer to a frame only through the steps $f_i$ and to the potential only through $A(x,f_i)$, and $\gamma$ maps faces of $U$ to faces of $\gamma U$. This proves (d).
\end{proof}

\subsection*{The field and its energy}
Let $E(A)$ be the lowest eigenvalue of $\cH_U(A)$ on the whole Fock space and
\[
D(A)=E(A)-E(0).
\]
Let $g>0$ and $H=(H_1,H_2,H_3)\in\R^3$, the applied field. A pair $(A,B)$ of a potential $A$ and a real function $B$ on the squares of $\Lambda$, with the value $B_i(x)$ on $[x;i]$, is \emph{admissible} if
\begin{itemize}
\item[(B1)] $B_i(x)-(\curl A)_i(x)\in2\pi\Z$ for all $x\in\Lambda$ and all $i$;
\item[(B2)] $\sum_i\bigl(B_i(x+d_i)-B_i(x)\bigr)=0$ for all $x\in\Lambda$;
\item[(B3)] $\sum_{x\in\Lambda}\sum_i(B_i(x)-H_i)^2<\infty$.
\end{itemize}
Condition (B3) is empty on the periodic cube. Here $B_i(x)$ is the flux through a square, and (B1) says that the potential determines it up to full turns. The energy of an admissible pair, and of an admissible pair and a unit vector $v$ of the Fock space, is
\begin{align*}
\cG(A,B)&=D(A)+\tfrac g2\sum_{x\in\Lambda}\sum_i(B_i(x)-H_i)^2,\\
\cG(A,B;v)&=\ip v{\cH_U(A)v}-E(0)+\tfrac g2\sum_{x\in\Lambda}\sum_i(B_i(x)-H_i)^2 .
\end{align*}
The sums are over the whole lattice, including the vacuum outside $U$. An \emph{equilibrium} is an admissible pair that minimizes $\cG(A,B)$ among all admissible pairs. For a function $B$ on the squares let
\[
F_i(B)=\sum_{[x;i]\text{ face of }U}B_i(x),\qquad X(B)=\sum_{i}\ \sum_{[x;i]\text{ face of }U}B_i(x)^2 .
\]
Finally, let $N_U=96\,(Q+2)\,|U|$. This is the number of electrons if all registers are valid and all labels are zero.

\section{The results}\label{sec:results}

\begin{theorem}[Periodic cube]\label{thm:periodic}
Let $L\ge4$ and $U=\Lambda=(\Z/L\Z)^3$.
\begin{enumerate}
\item[(i)] For every potential $A$ we have $D(A)\ge0$, the ground state of $\cH_U(A)$ is unique up to a factor, and it has exactly $N_U$ electrons. If $q\in\Z$ is not a multiple of $2L$, then $\ip w{\cH_U(A)w}\ge E(A)+1$ for every unit vector $w$ with exactly $N_U+q$ electrons.
\item[(ii)] For every potential $A$ and every real $B$ with {\rm(B1)},
\begin{equation}\label{eq:price}
\sum_i|F_i(B)|\le400\pi D(A)+100X(B).
\end{equation}
\item[(iii)] For all integers $m_1,m_2,m_3$ there is a potential $A$ such that $(A,B)$ with $B_i(x)=2\pi m_i/L^2$ is admissible.
\item[(iv)] Let $g>0$ and $H\in\R^3$. There is an equilibrium. If there are unit vectors with exactly $n$ electrons, then $\cG(A,B;v)$ attains its minimum over all admissible $(A,B)$ and all such $v$. If $n=N_U+q$ and $q$ is not a multiple of $2L$, then $\cG(A',B';w)\ge\cG(A,B)+1$ for every equilibrium $(A,B)$, every admissible $(A',B')$ and every unit vector $w$ with exactly $n$ electrons.
\item[(v)] Suppose that $|H_i|\le\min\{1/(800\pi g),1/400\}$ for $i=1,2,3$. Then
\[
\cG(A,B)-\cG(0,0)\ge\tfrac12D(A)+\tfrac g4X(B)
\]
for every admissible $(A,B)$, and $B=0$ on all squares for every equilibrium.
\end{enumerate}
\end{theorem}

So fields with net flux are allowed on the periodic cube, and they lose. For a fixed $q\ne0$ the cost in (i) and (iv) holds as soon as $2L>|q|$.

For $R\ge5$ let $U_R=\{x\in\Z^3:|x|\le R\}$, with the Euclidean norm. The applied field bends around this ball. We compare with the explicit pair
\begin{equation}\label{eq:trial}
\begin{aligned}
A^0_i(x)&=\tfrac12\bigl(H_{i+1}x_{i+2}-H_{i+2}x_{i+1}\bigr)\int_0^1\bigl(1-\eta(x+td_i)\bigr)\,dt,\qquad B^0=\curl A^0,\\
\eta(y)&=\Bigl(\frac R{\max(R,|y|)}\Bigr)^3 .
\end{aligned}
\end{equation}

\begin{theorem}[Ball in infinite vacuum]\label{thm:ball}
There is a constant $C>0$ such that the following holds for all real $R\ge5$, with $\Lambda=\Z^3$ and $U=U_R$.
\begin{enumerate}
\item[(i)] For every potential $A$ we have $D(A)\ge0$, the ground state of $\cH_U(A)$ is unique up to a factor, and it has exactly $N_U$ electrons. If $q\in\Z$ and $q\ne0$, then $\ip w{\cH_U(A)w}\ge E(A)+1$ for every unit vector $w$ with exactly $N_U+q$ electrons.
\item[(ii)] For every potential $A$ and every real $B$ with {\rm(B1)},
\begin{equation}\label{eq:priceball}
\sum_i|F_i(B)|\le400\pi D(A)+100X(B)+CR^2 .
\end{equation}
\item[(iii)] For all $H\in\R^3$ the pair $(A^0,B^0)$ is admissible, $D(A^0)=0$, and $B^0=0$ on all faces of $U$.
\item[(iv)] Theorem~\ref{thm:periodic}{\rm(iv)} holds for $U=U_R$, with ``$q\neq0$'' in place of ``$q$ is not a multiple of $2L$''.
\item[(v)] Let $g>0$ and suppose that $|H_i|\le\min\{1/(1200\pi g),1/600\}$ for $i=1,2,3$. For every admissible $(A,B)$ the function $B-B^0$ is square summable over all squares of $\Z^3$, and
\[
\cG(A,B)-\cG(A^0,B^0)\ge\tfrac12D(A)+\tfrac g8\sum_{x,i}\bigl(B_i(x)-B_i^0(x)\bigr)^2-g\,C R^2 .
\]
Every equilibrium satisfies $X(B)\le8CR^2$ and $\sum_{x,i}(B_i(x)-B^0_i(x))^2\le8CR^2$.
\end{enumerate}
\end{theorem}

\begin{corollary}[The field vanishes in the bulk]\label{cor:bulk}
There is a constant $C'$ such that for all $R\ge5$, all $g>0$, all $H$ with $|H_i|\le\min\{1/(1200\pi g),1/600\}$ and all equilibria $(A,B)$ for $U_R$, the mean of $B^2$ over the faces of $U_R$ is at most $C'/R$. In particular, if $g$ and such an $H$ are fixed and $R_n\to\infty$, then these means tend to $0$ for every choice of equilibria for $U_{R_n}$.
\end{corollary}

\begin{proof}
Let $n=\lfloor R/2\rfloor$. Then $2n\ge R-2\ge\frac35R$. If $-n\le x_i\le n-1$ for all $i$, then the vertices of $[x;1]$ have coordinates in $[-n,n]$ and norm at most $\sqrt3\,n\le R$. So $U_R$ has at least $(2n)^3\ge\frac{27}{125}R^3$ faces, and the claim follows from $X(B)\le8CR^2$.
\end{proof}

\begin{theorem}[Response to long transverse waves]\label{thm:response}
There are constants $c>0$ and $0<\ell_0<1$ such that the following holds for all $L\ge4$, with $U=\Lambda=(\Z/L\Z)^3$. Let $k\in\R^3$ with $Lk_i\in2\pi\Z$ for $i=1,2,3$, and let
\[
\zeta_i=e^{ik_i}-1,\qquad \ell=\Bigl(\sum_i|\zeta_i|^2\Bigr)^{1/2},\qquad 0<\ell\le\ell_0 .
\]
Let $z\in\C^3$ with $\sum_i|z_i|^2=1$ and $\sum_i\overline{\zeta_i}\,z_i=0$, and let $A_i(x)=\operatorname{Re}\bigl(z_ie^{ik\cdot x}\bigr)$. Then the function $s\mapsto D(sA)$ is twice continuously differentiable near $s=0$, its first derivative at $s=0$ is zero, and
\begin{equation}\label{eq:response}
\Upsilon_L(k,z):=\frac1{L^3}\,\frac{d^2}{ds^2}D(sA)\Big|_{s=0}\ge c .
\end{equation}
\end{theorem}

The gradient of a function $\alpha e^{ik\cdot x}$ on the lattice has the components $\alpha\zeta_ie^{ik\cdot x}$. So the condition on $z$ says that the wave is orthogonal to all gradients with the same $k$, and $\ell$ is the lattice version of $|k|$, with $\ell/|k|\to1$ as $k\to0$. The polarization $z$ may be complex, so both phases of the wave are included. Since $D$ is the full electronic energy, $\Upsilon_L$ contains the diamagnetic term. Our proof gives $\ell_0=\frac1{250}$ and $c=3\cdot10^{-16}$.

\begin{corollary}[Order of the limits]\label{cor:limits}
Let $\mathcal W$ be the set of all pairs $(k,z)\in\R^3\times\C^3$ with $\zeta\ne0$, $\sum_i|z_i|^2=1$ and $\sum_i\overline{\zeta_i}\,z_i=0$ for which there are arbitrarily large $L$ with $Lk\in2\pi\Z^3$. In {\rm(a)} and {\rm(b)} let $U=\Lambda=(\Z/L\Z)^3$.
\begin{enumerate}
\item[(a)] For every integer $q\ne0$ there is a number $L_q\ge4$ such that for all $L\ge L_q$ there are unit vectors with exactly $N_U+q$ electrons, and $\ip w{\cH_U(A)w}\ge E(A)+1$ for all these vectors $w$ and all potentials $A$.
\item[(b)] There are constants $c>0$ and $0<\ell_0<1$ such that
\begin{gather*}
\liminf_{L\to\infty,\ Lk\in2\pi\Z^3}\Upsilon_L(k,z)\ge c\qquad\text{for all }(k,z)\in\mathcal W\text{ with }\ell\le\ell_0,\\
\liminf_{(k,z)\in\mathcal W,\ k\to0}\ \ \liminf_{L\to\infty,\ Lk\in2\pi\Z^3}\Upsilon_L(k,z)\ge c .
\end{gather*}
\item[(c)] For every $\epsilon>0$ there is a pair $(k,z)\in\mathcal W$ with $|k_i|<\epsilon$ for all $i$ and $\ell<\epsilon$. So neither lower limit is over an empty set.
\end{enumerate}
\end{corollary}

\begin{proof}
(a) Let $L_q=4+|q|$. If $L\ge L_q$, then $0<|q|<2L$, so $q$ is not a multiple of $2L$, and Theorem~\ref{thm:periodic}(i) gives the inequality. There are $576\,Q\,L^3$ states of a single electron, and both $N_U=96(Q+2)L^3$ and $576\,Q\,L^3-N_U$ are larger than $L^3>|q|$. So there are unit vectors with $N_U+q$ electrons.

(b) Take the constants of Theorem~\ref{thm:response}. It gives $\Upsilon_L(k,z)\ge c$ for every $L\ge4$ that occurs in the first lower limit. For the second one note that $\ell\to0$ as $k\to0$.

(c) Let $m\ge4$ be an integer with $2\pi/m<\epsilon$, $k=(2\pi/m,0,0)$ and $z=(0,1,0)$. All multiples $L$ of $m$ satisfy $Lk\in2\pi\Z^3$. Moreover $\zeta_2=\zeta_3=0$ and $0<\ell=|e^{2\pi i/m}-1|\le2\pi/m$.
\end{proof}

\subsection*{Limits of the result}
Everything is at temperature zero and chemical potential zero and for a static classical field on the lattice. In Theorems~\ref{thm:periodic} and~\ref{thm:ball} the uniform applied field is below an explicit strength that does not depend on the sample. Above this strength we do not know at which field flux enters. On the periodic cube we do not say what a change of charge by a nonzero multiple of $2L$ costs. For the ball the result bounds an average over the inside and the squared distance to $B^0$. It gives no law for how the field falls off below the surface, and it uses the rule (H2) for unused registers. It says nothing about resistance or persistent currents. For the response to long waves we prove a positive lower limit, not a limit: it is open whether $\Upsilon_L(k,z)$ converges as the cube grows or as the wave gets longer. Theorem~\ref{thm:response} is a statement about amplitude zero in each periodic cube. We state no bound at a fixed positive amplitude, for which the sample could be sent to infinity before the amplitude goes to zero, and nothing for $k=0$ or for the ball. Positive temperature is open.

\section{One frame as a matrix}\label{sec:matrix}

In this section and in Sections~\ref{sec:bad} and~\ref{sec:count} we fix $U$ and a frame $f$ and drop $f$ from the notation. Let $\cE$ be the set of used registers $e=(x,i)$, and let $\cP$ be the set of pairs $p=(x,i)$ for which there is a square term (H4). Every face of $U$ corresponds to exactly one $p\in\cP$, and we call the elements of $\cP$ squares. The boundary of $p=(x,i)$ is
\[
\partial p=(x,i+1)+(x+f_{i+1},i+2)-(x+f_{i+2},i+1)-(x,i+2)\ \in\Z^{\cE} .
\]
We write $e\in p$ if $\partial p_e\ne0$. Every $e\in\cE$ lies in at least one and at most four squares. For $\theta\in\R^{\cE}$ let $(d\theta)_p=\sum_e\partial p_e\,\theta_e$. For real numbers $a=(a_p)_{p\in\cP}$ we consider the matrix
\[
T(a)=\sum_{p\in\cP}T_p(a_p),\qquad T_p(a_p)=\tfrac{51}{100}W_p^0+\tfrac{49}{200}\bigl(e^{ia_p}W_p^1+e^{-ia_p}W_p^{-1}\bigr)
\]
on $\ell^2(I^{\cE})$, where $W_p^s\delta_n=\prod_{e\in p}\kappa(n_e)\kappa(n_e+s\,\partial p_e)\,\delta_{n+s\partial p}$ if $n+s\,\partial p\in I^{\cE}$ and $W_p^s\delta_n=0$ otherwise. Let $\lambda(a)$ be its largest eigenvalue and $\lambda_0=\lambda(0)$.

\subsection*{Angles}
Let $\Theta=\frac\pi Q\Z/2\pi\Z$, a grid of $2Q$ points on the circle. The functions $\theta\mapsto(2Q)^{-|\cE|/2}e^{in\cdot\theta}$ with $n\in I^{\cE}$ are an orthonormal basis of $\ell^2(\Theta^{\cE})$. We identify them with the $\delta_n$. So $T(a)$ also acts on functions of the angles $\theta\in\Theta^{\cE}$. On functions of one angle let
\[
(Kh)(t)=\tfrac12h(t)+\tfrac14h\bigl(t+\tfrac\pi Q\bigr)+\tfrac14h\bigl(t-\tfrac\pi Q\bigr),
\]
and let $K_p$ be the product of the operators $K$ for the four angles $\theta_e$, $e\in p$. Let
\[
w(u)=\tfrac{51}{100}+\tfrac{49}{100}\cos u .
\]

\begin{lemma}\label{lem:matrix}
The following holds for all real numbers $a=(a_p)_{p\in\cP}$.
\begin{enumerate}
\item[(a)] $T_p(a_p)=K_p\,w\bigl((d\theta)_p+a_p\bigr)K_p$, where the factor in the middle is a multiplication operator. In particular $0\le T_p(a_p)\le1$, and the entries of $T_p(a_p)$ in the angle basis are nonnegative.
\item[(b)] $\lambda(a)\le\lambda_0$.
\item[(c)] The eigenvalue $\lambda(a)$ is simple, and it has a unit eigenvector $\varphi_a$ that is strictly positive on $\Theta^{\cE}$. In the basis $\delta_n$, $\varphi_a$ is a combination of those $\delta_n$ with
\begin{equation}\label{eq:gauss}
\sum_i\bigl(n(x,i)-n(x-f_i,i)\bigr)=0\ \text{ for all }x\in U,\qquad\sum_xn(x,i)=0\ \text{ for }i=1,2,3,
\end{equation}
where $n(x,i)=0$ if $(x,i)\notin\cE$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The function $e^{int}$ is an eigenfunction of $K$ with the eigenvalue $\kappa(n)$. Multiplication by $e^{is(d\theta)_p}$ maps $\delta_n$ to $\delta_{n+s\partial p}$, where the labels are read modulo $2Q$. Since $w(u)=\frac{51}{100}+\frac{49}{200}(e^{iu}+e^{-iu})$, the operator on the right side has the same terms as $T_p(a_p)$, and possibly further ones with $n+s\,\partial p\notin I^{\cE}$. But then a label passes from $Q-1$ to $-Q$ or from $-Q$ to $Q-1$, and one of the two operators $K_p$ contributes the factor $\kappa(-Q)=0$. The rest follows from $0\le K\le1$ and $\frac1{50}\le w\le1$.

(b) In the basis $\delta_n$ the modulus of every entry of $T(a)$ is at most the corresponding entry of $T(0)$, which is nonnegative. For a vector $v$ let $|v|$ be the vector of the moduli of its coefficients. Then $\ip v{T(a)v}\le\ip{|v|}{T(0)\,|v|}\le\lambda_0\|v\|^2$.

(c) Let $e\in p$. The entry of $T_p(a_p)$ between two points of $\Theta^{\cE}$ that differ by one grid step in $\theta_e$ is positive: let the first $K_p$ make this step and the second none. Every $e\in\cE$ lies in a square, so the nonnegative matrix $T(a)$ is irreducible, and the Perron--Frobenius theorem gives the first statement. The chain $\partial p$ has divergence zero at every site, and its coefficients for the axis $i$ sum to zero, for each $i$. So $T(a)$ preserves, for any prescribed values of the left sides of~\eqref{eq:gauss}, the span of the $\delta_n$ with these values. Since $\lambda(a)$ is simple, $\varphi_a$ lies in one of these spans. Its coefficient at $n=0$ is a positive multiple of $\sum_\theta\varphi_a(\theta)>0$. So it lies in the span for the values~$0$.
\end{proof}

\section{Ground state and cost of charge}\label{sec:charge}

We return to all frames. For a potential $A$ and a frame $f$ let $\lambda_f(A)=\lambda(a)$ for the phases $a_p=\alpha$ from~\eqref{eq:phase}.

\begin{lemma}\label{lem:charge}
For every finite $U\subset\Lambda$ and every $A$ we have $E(A)=-\sum_f\lambda_f(A)$. The ground state is unique up to a factor and has exactly $N_U$ electrons. Let $w$ be a unit vector with exactly $N_U+q$ electrons, where $q\ne0$ if $\Lambda=\Z^3$, and $q\notin2L\Z$ if $\Lambda=(\Z/L\Z)^3$. Then $\ip w{\cH_U(A)w}\ge E(A)+1$.
\end{lemma}

\begin{proof}
\emph{Lower bound.} For a basis state $\xi$ of the occupation basis and a frame $f$ let $n^f(\xi)\in I^{\cE_f}$ be the vector of the labels of the used registers of $f$, where we put $-Q$ for every invalid register. A square term is zero on $\xi$ if one of its registers is invalid. In the same way, the matrix $T_p$ is zero on $\delta_n$ if $n_e=-Q$ for some $e\in p$, and it never produces such an $n$, because $\kappa(-Q)=0$. Now consider a class of basis states that agree in everything except the labels of the valid used registers of $f$. On the span of this class the sum of the square terms of $f$ has the same entries as $-T(a)$ on the span of the vectors $\delta_{n^f(\xi)}$, which is invariant under $T(a)$. Hence this sum is at least $-\lambda_f(A)$ on the whole Fock space. Let $V$ be the sum of the penalties (H1)--(H3). It is diagonal, and its entries are the numbers of violated conditions. Therefore
\begin{equation}\label{eq:lower}
\cH_U(A)\ge-\sum_f\lambda_f(A)+V .
\end{equation}

\emph{Ground state.} On the states without invalid registers in which all unused registers have the label $0$, the square terms act as $-\sum_fT^f$, where $T^f$ acts on the factor $\ell^2(I^{\cE_f})$ of a tensor product. The product of the vectors $\varphi_a$ from Lemma~\ref{lem:matrix} for all frames violates no condition, by~\eqref{eq:gauss}. So it is an eigenvector with the eigenvalue $-\sum_f\lambda_f(A)$, and this is $E(A)$. Conversely, let $v$ be a unit vector with the energy $-\sum_f\lambda_f(A)$. Then~\eqref{eq:lower} gives $\ip v{Vv}\le0$, and so $Vv=0$, because $V$ is diagonal and nonnegative. So $v$ is a combination of states without invalid registers in which all unused registers have the label $0$, and the operators $\lambda_f(A)-T^f\ge0$ have the sum of their expectations in $v$ equal to zero. Hence each of them vanishes on $v$, and $v$ lies in the product of the top eigenspaces of the $T^f$, which are one-dimensional. By~\eqref{eq:gauss}, the sum of the labels of the third registers is zero in every frame. So the number of electrons is $48\,|U|\,(2+2+2Q)=N_U$.

\emph{Charge.} Let $\xi$ be a basis state with $V=0$. It has $N_U+2\sum_f\sum_xn(x,f,3)$ electrons. Fix $f$ and let $z(x)$ be the coordinate of $x$ in the direction $f_3$, with values in $\Z$ or in $\Z/L\Z$. We multiply the conservation law at $x$ by $z(x)$ and sum over $x\in U$. Both ends of every used bond are in $U$, so
\[
0=\sum_{x}z(x)\sum_i\bigl(n(x,i)-n(x-f_i,i)\bigr)=\sum_{x,i}\bigl(z(x)-z(x+f_i)\bigr)n(x,i)=-\sum_xn(x,3).
\]
This holds in $\Z$ or in $\Z/L\Z$. So the number of electrons of $\xi$ is $N_U$ or differs from $N_U$ by a multiple of $2L$, respectively. A vector $w$ as in the lemma is a combination of basis states with $N_U+q$ electrons. For all of these $V\ge1$, and the claim follows from~\eqref{eq:lower}.
\end{proof}

The last step is the known fact that a conserved current has the same flux through parallel sections, see~\cite[Section IV.B]{HFB04}. This proves Theorem~\ref{thm:periodic}(i) and Theorem~\ref{thm:ball}(i), because Lemma~\ref{lem:matrix}(b) gives
\begin{equation}\label{eq:rise}
D(A)=\sum_f\bigl(\lambda_f(0)-\lambda_f(A)\bigr),\qquad\text{with all summands nonnegative.}
\end{equation}

\section{The price of many bad squares}\label{sec:bad}

We fix a frame again and use the notation of Section~\ref{sec:matrix}. First we ask what it costs to lose the maximum of $w$ on many squares at once. The point of the next lemma is that there is no error proportional to the number of all squares.

\begin{lemma}\label{lem:flat}
Let $P\subseteq\cP$, let $T^P_p=\frac{92}{100}K_p^2$ for $p\in P$ and $T_p^P=T_p(a_p)$ for $p\notin P$, and let $T^P=\sum_pT^P_p$. Then the largest eigenvalue of $T^P$ is at most $\lambda_0-\frac1{16}|P|$.
\end{lemma}

\begin{proof}
As in Lemma~\ref{lem:matrix}(b) we may assume that $a=0$. Note that $K_p^2=W_p^0$. Since all entries of $T^P$ in the basis $\delta_n$ are nonnegative, there is a unit vector $v\ge0$ in this basis that maximizes the quadratic form of $T^P$. Let $J$ be the set of all $e$ that lie in some $p\in P$. We write $n=(z,y)$ with $y\in I^J$, and $v=v(z,y)$. Let $u(z)=\bigl(\sum_yv(z,y)^2\bigr)^{1/2}$ and $v'(z,y)=u(z)\chi(y)$, where
\[
\chi(y)=10001^{-|J|/2}\ \text{ if }|y_e|\le5000\text{ for all }e\in J,\qquad\chi(y)=0\ \text{ otherwise.}
\]
Both $v$ and $v'$ are unit vectors. We compare $\ip{v'}{T(0)v'}$ with $\ip v{T^Pv}$.

Let $p\in\cP$ and $s\in\{0,1,-1\}$. Then $W_p^s=W'\otimes W''$, where $W'$ acts on functions of $z$ and $W''$ on functions of $y$. Both have norm at most $1$ and nonnegative entries. With $\rho=\ip u{W'u}\in[0,1]$ the Cauchy--Schwarz inequality in $y$ gives
\[
\ip v{W_p^sv}=\sum_{z,z'}W'_{z'z}\,\ip{v(z',\cdot)}{W''v(z,\cdot)}\le\rho,\qquad\ip{v'}{W_p^sv'}=\rho\,\ip\chi{W''\chi}.
\]
The number $\ip\chi{W''\chi}$ is a product of at most four factors, one for each $e\in p\cap J$. Each of them is at least
\[
\frac{10000}{10001}\Bigl(1-\Bigl(\frac{5000\pi}{2Q}\Bigr)^2\Bigr)^2,
\]
because a shift by $0$ or $\pm1$ maps at least $10000$ of the $10001$ labels to such labels, and $\kappa(n)=\cos^2(\pi n/2Q)\ge1-(\pi n/2Q)^2$. So $\ip\chi{W''\chi}\ge0.999$, and it is $1$ if $p\cap J=\emptyset$. Summing over $s$ with the weights $\frac{51}{100}$, $\frac{49}{200}$, $\frac{49}{200}$ we obtain:
\begin{itemize}
\item if $p\cap J=\emptyset$, then $\ip{v'}{T_p(0)v'}\ge\ip v{T_p(0)v}$;
\item if $p\notin P$ and $p\cap J\ne\emptyset$, then $\ip{v'}{T_p(0)v'}\ge\ip v{T_p(0)v}-0.001$;
\item if $p\in P$, then $W'$ is the identity and $\rho=1$, so $\ip{v'}{T_p(0)v'}\ge0.999$, while $\ip v{T_p^Pv}\le0.92$.
\end{itemize}
Every $p\in P$ has four edges, and each of them lies in at most four squares. So at most $16|P|$ squares meet $J$, and
\[
\lambda_0\ge\ip{v'}{T(0)v'}\ge\ip v{T^Pv}+(0.999-0.92-16\cdot0.001)|P|=\ip v{T^Pv}+0.063\,|P| .\qedhere
\]
\end{proof}

\subsection*{Histories}
Let $[u]\in(-\pi,\pi]$ be the representative of $u\in\R/2\pi\Z$. We have $|[u+u']|\le|[u]|+|[u']|$. For $\theta,\theta'\in\Theta^{\cE}$ we say that the square $p$ is \emph{bad} for $(\theta,\theta')$ if
\[
\bigl|[(d\theta)_p+a_p]\bigr|\ge\tfrac45\qquad\text{or}\qquad\bigl|[\theta'_e-\theta_e]\bigr|\ge\tfrac1{20}\ \text{ for some }e\in p .
\]
Let $n\ge1$. A \emph{history} is a sequence $(\theta_0,\dots,\theta_n)$ in $\Theta^{\cE}$. We give it the weight
\begin{equation}\label{eq:weight}
\varphi_a(\theta_0)\,\Bigl(\prod_{s=0}^{n-1}\bigl(e^{4000\,T(a)}\bigr)(\theta_s,\theta_{s+1})\Bigr)\,\varphi_a(\theta_n)\ \ge0 .
\end{equation}
The sum of all weights is $e^{4000n\lambda(a)}$, since $\varphi_a$ is a unit eigenvector. We call $s\in\{0,\dots,n-1\}$ the time and say that $(p,s)$ is bad if $p$ is bad for $(\theta_s,\theta_{s+1})$.

\begin{lemma}\label{lem:bad}
Let $\cB\subseteq\cP\times\{0,\dots,n-1\}$. The total weight of the histories for which all elements of $\cB$ are bad is at most $\exp\bigl(4000n\lambda_0-200|\cB|\bigr)$.
\end{lemma}

\begin{proof}
\emph{One interval.} Let $\cB\subseteq\cP$, and let $N(\theta,\theta')$ be the entry of $e^{4000T(a)}$ if all $p\in\cB$ are bad for $(\theta,\theta')$, and $0$ otherwise. We show that $N$ is bounded entrywise by a nonnegative matrix of norm at most $\exp(4000\lambda_0-200|\cB|)$.

We expand the exponential series and all matrix products. By Lemma~\ref{lem:matrix}(a), $e^{4000T(a)}(\theta,\theta')$ is a sum over all words $p_1\dots p_\ell$ of squares and all sequences $\theta=\vartheta_0,\eta_1,\vartheta_1,\dots,\eta_\ell,\vartheta_\ell=\theta'$ in $\Theta^{\cE}$ of the nonnegative weights
\[
\frac{4000^\ell}{\ell!}\prod_{m=1}^\ell K_{p_m}(\vartheta_{m-1},\eta_m)\,w\bigl((d\eta_m)_{p_m}+a_{p_m}\bigr)\,K_{p_m}(\eta_m,\vartheta_m).
\]
We call such a word with its sequence a path and $p_m$ its letters. A letter $p$ moves only the angles $\theta_e$ with $e\in p$, each of them by at most two grid steps, that is, by at most $2\pi/Q$.

Consider a path that contributes to $N(\theta,\theta')$. We say that a letter \emph{touches} $p$ if it is $p$ or shares an edge with $p$. Let $M$ be the set of those $p\in\cB$ that are touched by at least $10^8$ letters, and let $P=\cB\setminus M$.

Let $p\in P$. Each angle of $p$ moves by at most $10^8\cdot2\pi/Q<10^{-8}$ along the whole path. So no displacement reaches $\frac1{20}$. Since $p$ is bad, its phase at the beginning satisfies $|[(d\theta)_p+a_p]|\ge\frac45$, and $|[(d\eta_m)_p+a_p]|\ge\frac35$ for all $m$. Therefore $w\le0.51+0.49\cos\frac35<0.92$ for every letter $p_m=p$.

Let $M^+$ be the set of all squares that are touched by some $p\in M$. It has at most $16|M|$ elements. If we count the letters that touch $p$ and sum over $p\in M$, we get at least $10^8|M|$. Every letter is counted at most $16$ times, since it touches at most $16$ squares. So at least $10^8|M|/16$ letters of the path are in $M^+$. We give every letter in $M^+$ the additional factor $1.001$, once, no matter how many elements of $M$ it touches. Since $\log1.001>\frac1{2000}$, all these factors together are at least $e^{3125|M|}$.

So the weight of the path is at most $e^{-3125|M|}$ times the weight that it gets if $w$ is replaced by $0.92$ for all letters in $P$ and if all letters in $M^+$ get the factor $1.001$. The sum of the changed weights over \emph{all} paths from $\theta$ to $\theta'$ is an entry of $e^{4000T'}$ with
\[
T'=T^P+0.001\sum_{p\in M^+}T_p^P .
\]
By Lemma~\ref{lem:flat} and $0\le T_p^P\le1$, the largest eigenvalue of $T'$ is at most $\lambda_0-\frac1{16}|P|+0.016|M|$. Hence $N$ is bounded entrywise by a sum of nonnegative matrices, one for every decomposition $\cB=P\cup M$, with norms at most
\[
\exp\bigl(-3125|M|+4000\lambda_0-250|P|+64|M|\bigr)\le\exp\bigl(4000\lambda_0-250|\cB|\bigr).
\]
There are $2^{|\cB|}$ decompositions, and $2e^{-250}<e^{-200}$.

\emph{All intervals.} For $\cB\subseteq\cP\times\{0,\dots,n-1\}$ we use this for every time $s$ and the set of all $p$ with $(p,s)\in\cB$. The total weight in question is $\ip{\varphi_a}{N_0N_1\cdots N_{n-1}\varphi_a}$ with the corresponding matrices $N_s\ge0$. Since $\varphi_a\ge0$, we may replace every $N_s$ by its bound. Now $\varphi_a$ is a unit vector, so the result is at most the product of the norms.
\end{proof}

The proof uses no independence, neither between the intervals nor between squares that share an edge. If a few fast edges make many squares bad, the factors $1.001$ are still counted only once per letter.

\section{Net flux forces long defects}\label{sec:count}

We keep the frame $f$. A cube with base $c\in U$ has the vertices $c+\epsilon_1f_1+\epsilon_2f_2+\epsilon_3f_3$ with $\epsilon_i\in\{0,1\}$. Let $\cC$ be the set of the bases of those cubes that have all vertices in $U$. We identify a cube with its base. It has six faces, and we put
\[
(da)_c=\sum_i\bigl(a_{(c+f_i,i)}-a_{(c,i)}\bigr).
\]
Then $d(d\theta)=0$ for $\theta\in\R^{\cE}$, because every edge of the cube occurs twice with opposite signs. A square lies in at most two cubes of $\cC$, and if there are two, it has opposite signs in them. Let $b$ be the number of squares that lie in exactly one cube of $\cC$. If $U=\Lambda$ is the whole periodic cube, then $b=0$.

\begin{lemma}\label{lem:flux}
For arbitrary real numbers $a=(a_p)$ let $\beta_c=[(da)_c]$ and
\[
S=\frac1{2\pi}\sum_{c\in\cC}\beta_c,\qquad\nu=\#\{c\in\cC:|\beta_c|>1\}.
\]
Then $|S|\le400\,(\lambda_0-\lambda(a))+6\nu+b$.
\end{lemma}

For the proof we consider histories as in~\eqref{eq:weight}. For $p\in\cP$ and $e\in\cE$ let
\[
\phi_{p,s}=[(d\theta_s)_p+a_p]\quad(0\le s\le n),\qquad u_{e,s}=[\theta_{e,s+1}-\theta_{e,s}]\quad(0\le s<n).
\]

\subsection*{Defects and their currents}
Let
\[
m_{c,s}=\frac{\beta_c-(d\phi_s)_c}{2\pi},\qquad J_{p,s}=\frac{\phi_{p,s+1}-\phi_{p,s}-(du_s)_p}{2\pi}.
\]
Modulo $2\pi$ we have $d\phi_s\equiv d(d\theta_s+a)=da\equiv\beta$ and $\phi_{s+1}-\phi_s\equiv d(\theta_{s+1}-\theta_s)\equiv du_s$. So these numbers are integers. Since $d(du_s)=0$,
\begin{equation}\label{eq:cont}
m_{c,s+1}-m_{c,s}+(dJ_s)_c=0\qquad(0\le s<n).
\end{equation}
So $m$ is a density of integer defects in the cubes, and $J$ is their current through the squares. We need four facts.
\begin{itemize}
\item[(F1)] $|m_{c,s}|\le3$, because $|\beta_c|+6\pi\le7\pi$ and $m_{c,s}$ is an integer.
\item[(F2)] $\bigl|\sum_cm_{c,s}-S\bigr|\le\frac b2$. In $\sum_c(d\phi_s)_c$ the squares that lie in two cubes cancel, and the others contribute at most $\pi$ each.
\item[(F3)] If $s<n$, $|\beta_c|\le1$ and no face of $c$ is bad at time $s$, then $m_{c,s}=0$, because $1+6\cdot\frac45<2\pi$.
\item[(F4)] If $(p,s)$ is not bad, then $J_{p,s}=0$. In this case $|\phi_{p,s}+(du_s)_p|\le\frac45+\frac4{20}<\pi$, so this number is equal to its representative $\phi_{p,s+1}$.
\end{itemize}

\subsection*{The set of retained defects}
Let $\Gamma$ be the graph with the vertices $(c,s)$, $c\in\cC$, $0\le s<n$, in which $(c,s)$ is joined to $(c',s)$ if $c$ and $c'$ share a face, and to $(c,s\pm1)$. Every vertex has at most $8$ neighbors. We call $(c,s)$ \emph{marked} if $m_{c,s}\ne0$ or if $J_{p,s}\ne0$ for a face $p$ of $c$. We call $(c,s)$ a \emph{root} if $s=0$ or if $c$ has a face that lies in no other cube of $\cC$. There are at most $|\cC|+nb$ roots. Let $\cK$ be the union of those connected components of the graph induced on the marked vertices that contain a root.

\begin{lemma}\label{lem:retained}
For every $s$ with $0\le s<n$ we have $\sum_{c:(c,s)\notin\cK}m_{c,s}=0$. Hence $|\cK|\ge\frac n3\bigl(|S|-\frac b2\bigr)$.
\end{lemma}

\begin{proof}
For $s=0$ all vertices are roots, so $m_{c,0}=0$ if $(c,0)\notin\cK$. Suppose that the claim holds for $s$ and that $s+1<n$. We sum~\eqref{eq:cont} over all $c$ with $(c,s)\notin\cK$. Let $J_{p,s}\ne0$. If $p$ lies in two cubes $c,c'$, then $(c,s)$ and $(c',s)$ are both marked and they are neighbors. So both are in $\cK$ or neither is, and in the sum their contributions cancel. If $p$ lies in one cube $c$ only, then $(c,s)$ is a marked root, so it is in $\cK$ and does not occur in the sum. Hence the sum of $m_{c,s+1}$ over all $c$ with $(c,s)\notin\cK$ is zero. Finally, if $m_{c,s+1}\ne0$, then $(c,s+1)$ is marked, and by~\eqref{eq:cont} so is $(c,s)$. They are neighbors, so $(c,s)\in\cK$ if and only if $(c,s+1)\in\cK$. So the same sum over all $c$ with $(c,s+1)\notin\cK$ is zero too.

By (F2) it follows that $\bigl|\sum_{c:(c,s)\in\cK}m_{c,s}\bigr|\ge|S|-\frac b2$, and by (F1) at least a third of this number of vertices of $\cK$ have time $s$.
\end{proof}

\begin{lemma}\label{lem:rooted}
Let $\Gamma$ be a finite graph in which every vertex has at most $8$ neighbors, and let $\mathcal R$ be a set of vertices. Then
\[
\sum_{\cK}e^{-8|\cK|}\le e^{|\mathcal R|},
\]
where the sum is over all sets $\cK$ of vertices such that every connected component of the graph induced on $\cK$ meets $\mathcal R$.
\end{lemma}

\begin{proof}
We use induction on the number of vertices. If $\mathcal R$ is empty, only $\cK=\emptyset$ occurs. Otherwise let $r\in\mathcal R$. The sets $\cK$ with $r\notin\cK$ are sets of the same kind for $\Gamma\setminus r$ and $\mathcal R\setminus\{r\}$. If $r\in\cK$, then $\cK\setminus\{r\}$ is a set of this kind for $\Gamma\setminus r$ and the union of $\mathcal R\setminus\{r\}$ and the set of the neighbors of $r$: a component of $\cK\setminus\{r\}$ contains a neighbor of $r$ or is a component of $\cK$. By induction the sum is at most $e^{|\mathcal R|-1}+e^{-8}e^{|\mathcal R|-1+8}=2e^{|\mathcal R|-1}<e^{|\mathcal R|}$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:flux}]
We fix a set $\cK$ with $k$ elements and bound the total weight of the histories for which it is the set of retained defects. There are at most $6k$ pairs $(p,s)$ such that $p$ is a face of some $c$ with $(c,s)\in\cK$. Every $(c,s)\in\cK$ is marked. If $|\beta_c|\le1$, then by (F3) and (F4) a face of $c$ is bad at time $s$. At most $n\nu$ elements of $\cK$ have $|\beta_c|>1$, and every pair $(p,s)$ belongs to at most two elements of $\cK$. So at least $\frac12(k-n\nu)$ of these at most $6k$ pairs are bad. Let $k'$ be the smallest nonnegative integer that is at least $\frac12(k-n\nu)$. We choose $k'$ bad pairs. There are at most $2^{6k}$ choices, and by Lemma~\ref{lem:bad} the total weight is at most
\[
2^{6k}\exp\bigl(4000n\lambda_0-200k'\bigr)\le\exp\bigl(4000n\lambda_0-95k+100n\nu\bigr),
\]
because $6\log2<5$. By Lemma~\ref{lem:retained}, $e^{-87k}\le\exp\bigl(-29n(|S|-\frac b2)\bigr)$. We sum over all $\cK$ and use Lemma~\ref{lem:rooted} for the remaining factor $e^{-8k}$. Since the sum of all weights is $e^{4000n\lambda(a)}$, we get
\[
e^{4000n\lambda(a)}\le\exp\Bigl(4000n\lambda_0+100n\nu-29n\bigl(|S|-\tfrac b2\bigr)+|\cC|+nb\Bigr).
\]
We take logarithms, divide by $n$ and let $n\to\infty$ with $U$ and $a$ fixed. This gives $29|S|\le4000(\lambda_0-\lambda(a))+100\nu+\frac{31}2b$, which is more than the claim.
\end{proof}

The limit $n\to\infty$ only computes the eigenvalue $\lambda(a)$ of a fixed finite matrix. The constants do not depend on $U$ or $a$, so no limits are exchanged.

\section{The price of magnetic flux}\label{sec:price}

\begin{proof}[Proof of Theorem~\ref{thm:periodic}{\rm(ii)} and Theorem~\ref{thm:ball}{\rm(ii)}]
Let $B$ satisfy (B1), and let $i\in\{1,2,3\}$. We use the frame $f=(d_{i+1},d_{i+2},d_i)$. By~\eqref{eq:phase} the phase of the square $(x,1)$ of this frame is $2A_{i+2}(x)$, that of $(x,2)$ is $-2A_{i+1}(x)$, and that of $(x,3)$ is $0$. So for a cube $c$
\[
(da)_c=2\bigl(A_{i+2}(c+d_{i+1})-A_{i+2}(c)\bigr)-2\bigl(A_{i+1}(c+d_{i+2})-A_{i+1}(c)\bigr)=2(\curl A)_i(c),
\]
and $\beta_c=[2B_i(c)]$ by (B1). For all $t\in\R$ we have
\[
\bigl|t-\tfrac12[2t]\bigr|\le4t^2,\qquad\bigl|[2t]\bigr|>1\ \Rightarrow\ 1\le4t^2 .
\]
Indeed, if $|t|<\frac\pi2$, then $[2t]=2t$ and the left side of the first inequality is zero. If $|t|\ge\frac\pi2$, then it is at most $|t|+\frac\pi2\le2|t|\le4t^2$. The second statement follows from $|[2t]|\le|2t|$. Let $X_i'$ be the sum of $B_i(c)^2$ over $c\in\cC$, and let $D_i=\lambda_f(0)-\lambda_f(A)$. Lemma~\ref{lem:flux} gives
\[
\Bigl|\sum_{c\in\cC}B_i(c)\Bigr|\le\pi|S|+4X_i'\le400\pi D_i+(24\pi+4)X_i'+\pi b\le400\pi D_i+100X_i'+\pi b .
\]
The set $\cC$ and the number $b$ are the same for $i=1,2,3$. By~\eqref{eq:rise}, $D_1+D_2+D_3\le D(A)$. On the periodic cube, $b=0$ and $\cC=\Lambda$, so all squares occur, and~\eqref{eq:price} follows by summing over $i$.

Now let $U=U_R$. For $t\ge1$ we claim
\begin{equation}\label{eq:shell}
\#\{x\in\Z^3:t-3\le|x|\le t+3\}\le600\,t^2 .
\end{equation}
The unit cubes centered at these points are disjoint and lie between the spheres of radius $t-4$ and $t+4$. If $t\ge4$, their number is at most $\frac{4\pi}3(24t^2+128)\le\frac{4\pi}3\cdot32t^2$. If $1\le t\le4$, it is at most $\frac{4\pi}3(t+4)^3\le\frac{4\pi}3\cdot125t^2$, since $(t+4)^3/t^2$ is decreasing for $t\le8$. Let $[x;i]$ be a face of $U_R$. If $|x|\le R-3$, then the two cubes that contain this face have all their vertices in $U_R$. So by~\eqref{eq:shell} there are at most $1800R^2$ faces that do not lie in two cubes of $\cC$. This bounds $b$ and the number of faces $[x;i]$ with $x\notin\cC$. On the latter we use $|B_i(x)|\le1+B_i(x)^2$. Summing over $i$ we obtain~\eqref{eq:priceball} with $(3\pi+1)\cdot1800$ in place of $C$.
\end{proof}

\section{The periodic cube}\label{sec:periodic}

\begin{proof}[Proof of Theorem~\ref{thm:periodic}{\rm(iii)}]
It is enough to find a potential with $\curl A\equiv B$ modulo $2\pi$ if only one of the three numbers, $m=m_i$, is nonzero, because $\curl$ is linear. Condition (B2) holds for constant $B_i$. Let $j=i+1$, $k=i+2$ and $\mu=2\pi m/L^2$. We use the representatives $x_j,x_k\in\{0,\dots,L-1\}$ and put
\[
A_k(x)=\mu x_j,\qquad A_j(x)=-\mu Lx_k\ \text{ if }x_j=L-1,\qquad A_j(x)=0\ \text{ if }x_j<L-1,\qquad A_i=0 .
\]
Since $A$ does not depend on $x_i$, the curl has only the component $i$. This is $A_k(x+d_j)-A_k(x)-\bigl(A_j(x+d_k)-A_j(x)\bigr)$. If $x_j<L-1$, it is equal to $\mu$. If $x_j=L-1$ and $x_k<L-1$, it is $-\mu(L-1)+\mu L=\mu$. If $x_j=x_k=L-1$, it is $-\mu(L-1)-\mu L(L-1)=\mu-\mu L^2=\mu-2\pi m$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:periodic}{\rm(v)}]
All squares are faces of $U$, and $D(0)=0$. Expanding the squares we get
\[
\cG(A,B)-\cG(0,0)=D(A)+\tfrac g2X(B)-g\sum_iH_iF_i(B).
\]
Let $h=\max_i|H_i|$. By~\eqref{eq:price} the last term is at least $-gh\,(400\pi D(A)+100X(B))$. By assumption $400\pi gh\le\frac12$ and $100gh\le\frac g4$. This proves the inequality. For an equilibrium the left side is at most $0$. Since $D(A)\ge0$, it follows that $X(B)=0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:periodic}{\rm(iv)} and Theorem~\ref{thm:ball}{\rm(iv)}]
We prove both together. For the ball we use that $(A^0,B^0)$ is admissible, which is shown in the next section. Let $\mathcal S$ be the set of all unit vectors of the Fock space or the set of those with exactly $n$ electrons, assumed to be nonempty. Let $(A^m,B^m,v^m)$ be a minimizing sequence for $\cG(A,B;v)$ among all admissible pairs and $v\in\mathcal S$. The infimum is finite, because there is an admissible pair, and because $\cH_U(A)$ is at least minus the number of its terms. If we change values of $A$ by multiples of $2\pi$, then neither $\cH_U(A)$ nor (B1) changes. So we may assume that all $A^m_i(x)$ are in $[-\pi,\pi]$. The sums $\sum(B_i^m(x)-H_i)^2$ are bounded, and so is every sequence $B_i^m(x)$. By a diagonal argument we may assume that $A^m_i(x)$ and $B^m_i(x)$ converge for all $x$ and $i$, and that $v^m$ converges in the compact set $\mathcal S$. Conditions (B1) and (B2) hold for the limit $(A,B,v)$. By Fatou's lemma $\sum(B_i(x)-H_i)^2$ is at most the lower limit of these sums. The matrix $\cH_U(A)$ depends continuously on finitely many values of $A$. So $(A,B)$ is admissible, and $(A,B,v)$ is a minimum.

If $\mathcal S$ is the set of all unit vectors, then $(A,B)$ is an equilibrium, since $\cG(A,B)=\min_v\cG(A,B;v)$. Finally, let $w$ have $N_U+q$ electrons with $q$ as in the theorem. Lemma~\ref{lem:charge} for the potential $A'$ gives $\cG(A',B';w)\ge\cG(A',B')+1\ge\cG(A,B)+1$ for every equilibrium $(A,B)$.
\end{proof}

\section{The ball in infinite vacuum}\label{sec:ball}

In this section $\Lambda=\Z^3$, $U=U_R$ with $R\ge5$, and $h=\max_i|H_i|$. We write $O(\cdot)$ for bounds with absolute constants, which do not depend on $R$, $g$, $H$, $A$ or $B$.

\subsection*{The comparison field}
For $y\in\R^3$ let $\mathcal A(y)=\frac12(1-\eta(y))\,H\times y$ and $\phi(y)=\frac12\eta(y)\,H\cdot y$ with $\eta$ from~\eqref{eq:trial}. Both are continuous. They are smooth for $|y|\ne R$, and $\mathcal A(y)=0$ for $|y|\le R$. The component $(H\times y)_i$ does not depend on $y_i$. So $A^0_i(x)$ is the integral of $\mathcal A$ along the bond from $x$ to $x+d_i$. If both ends of a bond are in $U$, the whole bond lies in the ball, and $A^0=0$ on it. Hence $\cH_U(A^0)=\cH_U(0)$, $D(A^0)=0$, and $B^0=0$ on all faces of $U$. Conditions (B1) and (B2) hold, since $B^0$ is a real curl.

For $r=|y|>R$, where $\eta=R^3/r^3$, the formulas $\nabla\times(H\times y)=2H$ and $y\times(H\times y)=r^2H-(H\cdot y)y$ give
\begin{equation}\label{eq:dipole}
\nabla\times\mathcal A=(1-\eta)H+\frac{3R^3}{2r^5}\bigl(r^2H-(H\cdot y)y\bigr)=H+\frac{R^3}2\Bigl(\frac H{r^3}-\frac{3(H\cdot y)y}{r^5}\Bigr)=H+\nabla\phi .
\end{equation}
So outside the ball $\mathcal A$ describes the applied field plus a dipole field. For $|y|<R$ we have $\nabla\times\mathcal A=0$ and $\nabla\phi=\frac12H$. Let $\mathbf 1_U$ be the function on the squares that is $1$ on the faces of $U$ and $0$ elsewhere.

\begin{lemma}\label{lem:eps}
Define $\varepsilon$ on the squares of $\Z^3$ by
\begin{equation}\label{eq:eps}
B^0_i(x)-H_i=\phi(x)-\phi(x-d_i)-\tfrac32H_i\mathbf 1_U([x;i])+\varepsilon_i(x).
\end{equation}
Then $\sum_{x,i}\varepsilon_i(x)^2=O(h^2R^2)$. Moreover $\sum_{x\in\Z^3}\phi(x)^2<\infty$, and $(A^0,B^0)$ is admissible.
\end{lemma}

\begin{proof}
If $|x|<R-3$, then $[x;i]$ is a face of $U$, $B^0_i(x)=0$ and $\phi(x)-\phi(x-d_i)=\frac12H_i$. So $\varepsilon_i(x)=0$.

Let $R-3\le|x|\le R+3$. The first derivatives of $\mathcal A$ and $\phi$ are $O(h)$ on both sides of the sphere, because $|y||\nabla\eta(y)|=3\eta(y)\le3$ for $|y|>R$. So $\mathcal A$ and $\phi$ are Lipschitz continuous with constant $O(h)$. The number $B^0_i(x)$ does not change if we subtract the constant vector $\mathcal A(x)$ from $\mathcal A$ on the boundary of the square. So $B^0_i(x)=O(h)$ and $\varepsilon_i(x)=O(h)$. By~\eqref{eq:shell} these $x$ contribute $O(h^2R^2)$ to the sum.

Let $|x|>R+3$. Then $[x;i]$ is not a face of $U$. The square $[x;i]$ and the bond from $x-d_i$ to $x$ lie in the region $|y|\ge|x|-2\ge\max(R,\frac12|x|)$. By Stokes's theorem and~\eqref{eq:dipole}, $B_i^0(x)-H_i$ is the mean of $\partial_i\phi$ over the square, and $\phi(x)-\phi(x-d_i)$ is its mean over the bond. In this region the second derivatives of $\phi$ are $O(hR^3/|x|^4)$. So $\varepsilon_i(x)=O(hR^3/|x|^4)$. By~\eqref{eq:shell} there are $O(k^2)$ points with $k\le|x|<k+1$. So these $x$ contribute
\[
O(h^2R^6)\sum_{k\ge\lfloor R\rfloor}k^2\cdot k^{-8}=O(h^2R).
\]

For $|x|>R$ we have $|\phi(x)|=O(hR^3/|x|^2)$, so $\sum\phi(x)^2$ converges by the same count. Now all terms on the right side of~\eqref{eq:eps} are square summable, and (B3) holds for $B^0$.
\end{proof}

This proves Theorem~\ref{thm:ball}(iii).

\begin{proof}[Proof of Theorem~\ref{thm:ball}{\rm(v)}]
Let $(A,B)$ be admissible and $Z=B-B^0$. By (B3) for $B$ and $B^0$, $Z$ is square summable. It satisfies (B2). Since $\phi$ is square summable, we may rearrange and get
\[
\sum_{x,i}Z_i(x)\bigl(\phi(x)-\phi(x-d_i)\bigr)=\sum_x\phi(x)\sum_i\bigl(Z_i(x)-Z_i(x+d_i)\bigr)=0 .
\]
On the faces of $U$ we have $Z=B$. So~\eqref{eq:eps} gives
\begin{align*}
\cG(A,B)-\cG(A^0,B^0)&=D(A)+\tfrac g2\sum Z^2+g\sum_{x,i}Z_i(x)\bigl(B^0_i(x)-H_i\bigr)\\
&=D(A)+\tfrac g2\sum Z^2-\tfrac{3g}2\sum_iH_iF_i(B)+g\sum_{x,i}Z_i(x)\varepsilon_i(x).
\end{align*}
Let $C_1$ be the constant in~\eqref{eq:priceball} and $\sum\varepsilon^2\le C_2h^2R^2$. The assumption on $H$ says that $600\pi gh\le\frac12$ and $150gh\le\frac g4$. So by~\eqref{eq:priceball}
\[
\tfrac{3g}2\Bigl|\sum_iH_iF_i(B)\Bigr|\le\tfrac12D(A)+\tfrac g4X(B)+\tfrac32ghC_1R^2,\qquad X(B)\le\sum Z^2 .
\]
Moreover $Z_i(x)\varepsilon_i(x)\ge-\frac18Z_i(x)^2-2\varepsilon_i(x)^2$. Together,
\[
\cG(A,B)-\cG(A^0,B^0)\ge\tfrac12D(A)+\tfrac g8\sum Z^2-g\bigl(\tfrac32hC_1+2h^2C_2\bigr)R^2 .
\]
Since $h\le\frac1{600}$, the claim holds with $C=C_1+C_2$, and this $C$ also works in~\eqref{eq:priceball}. For an equilibrium the left side is at most $0$. So $\frac g8\sum Z^2\le gCR^2$, and $X(B)\le\sum Z^2\le8CR^2$.
\end{proof}

The factor $\frac32$ in this proof is the reason for the smaller bound on $H$ in Theorem~\ref{thm:ball}. The field that bends around the ball is stronger at the equator by this factor.

\section{Long waves and integer histories}\label{sec:waves}

In this section and in Sections~\ref{sec:marks} and~\ref{sec:shift} we prove Theorem~\ref{thm:response}. Let $L\ge4$ and $U=\Lambda=(\Z/L\Z)^3$. Let $k$, $z$, $\zeta$, $\ell$ and $A$ be as in the theorem, with $\ell\le\frac1{250}$.

\subsection*{A frame and a current along the wave}
By the definition of the curl, $(\curl A)_i(x)=\operatorname{Re}(\gamma_ie^{ik\cdot x})$ with $\gamma_i=\zeta_{i+1}z_{i+2}-\zeta_{i+2}z_{i+1}$, and Lagrange's identity gives
\[
\sum_i|\gamma_i|^2=\sum_i|\zeta_i|^2\sum_i|z_i|^2-\Bigl|\sum_i\overline{\zeta_i}\,z_i\Bigr|^2=\ell^2 .
\]
There is an $i$ with $e^{ik_i}\ne1$. Then also $e^{ik_i}\ne-1$, because $|\zeta_i|<2$. So $e^{2ik_i}\ne1$, and $\sum_xe^{2ik\cdot x}=0$, since a translation by $d_i$ multiplies this sum by $e^{2ik_i}$. With $2(\operatorname{Re}u)^2=|u|^2+\operatorname{Re}u^2$ we get $\sum_x(\curl A)_i(x)^2=\frac12L^3|\gamma_i|^2$ for every $i$.

We choose an $i$ with $|\gamma_i|^2\ge\frac13\ell^2$ and keep the frame $f=(d_{i+1},d_{i+2},d_i)$ for the rest of the proof. We use the notation of Section~\ref{sec:matrix} for this frame, and $a=(a_p)$ are its phases~\eqref{eq:phase} for the potential $A$. The potential $sA$ has the phases $sa$. In Section~\ref{sec:price} we saw that $(da)_c=2(\curl A)_i(c)$. So
\begin{equation}\label{eq:da}
|(da)_c|\le2\ell\ \text{ for all }c,\qquad\tfrac23\ell^2L^3\le\sum_c(da)_c^2\le2\ell^2L^3 .
\end{equation}

For a real function $u$ on $\Lambda$ and a square $p=(x,j)$ let $(d^*u)_p=u(x-f_j)-u(x)$. These are the values of $u$ at the two cubes that contain $p$, with the signs of $p$ in $(da)_c$. So $\sum_pa_p(d^*u)_p=\sum_c(da)_cu(c)$. For $r\in\R^{\cP}$ let $\partial r=\sum_pr_p\,\partial p\in\R^{\cE}$. Since $d(d\theta)=0$ for all $\theta$, we have $\partial(d^*u)=0$ for all $u$. So $d^*u$ is a conserved current. We use the function $\psi(c)=(da)_c/\ell^2$. By~\eqref{eq:da},
\begin{equation}\label{eq:psi}
|\psi(c)|\le\frac2\ell,\qquad|\psi(c+f_j)-\psi(c)|\le2,\qquad\sum_c(da)_c\,\psi(c)\ge\tfrac23L^3 .
\end{equation}
For the second bound note that $\psi(c+d_j)-\psi(c)=2\ell^{-2}\operatorname{Re}(\gamma_i\zeta_je^{ik\cdot c})$.

\subsection*{The second derivative and a variance}
By~\eqref{eq:rise}, $D(sA)$ is a sum over all $48$ frames of nonnegative terms $\lambda(0)-\lambda(sa)$, each with the matrix and the phases of its frame. By Lemma~\ref{lem:matrix}(c) the number $\lambda(sa)$ is a simple zero of the characteristic polynomial of $T(sa)$, whose coefficients are smooth in $s$. So $\lambda(sa)$ is a smooth function of $s$, by the implicit function theorem, and so is $D(sA)$. Each term is zero at $s=0$ and has a minimum there. So its first derivative at $0$ is zero and its second one is nonnegative. Hence, with the term of our frame only,
\begin{equation}\label{eq:oneframe}
\frac{d^2}{ds^2}D(sA)\Big|_{s=0}\ge-\lambda'',\qquad\lambda''=\frac{d^2}{ds^2}\lambda(sa)\Big|_{s=0} .
\end{equation}
Let $\tau=10^{10}$. For integers $N\ge1$ let
\[
Z_N(s)=e^{-N\tau\lambda_0}\ip{\varphi_0}{e^{N\tau T(sa)}\varphi_0} .
\]

\begin{lemma}\label{lem:second}
There is a number $C_0$ that does not depend on $N$ such that $-Z_N''(0)\le-N\tau\lambda''+C_0$.
\end{lemma}

\begin{proof}
Let $P_s$ be the orthogonal projection onto the eigenspace of $T(sa)$ for $\lambda(sa)$. It is the adjugate of $\lambda(sa)-T(sa)$ divided by its trace, so it is smooth in $s$. Since $T(sa)$ is self-adjoint, $e^{N\tau T(sa)}\ge e^{N\tau\lambda(sa)}P_s$. So
\[
Z_N(s)\ge e^{N\tau(\lambda(sa)-\lambda_0)}\rho(s),\qquad\rho(s)=\ip{\varphi_0}{P_s\varphi_0} ,
\]
with equality for $s=0$. Hence the second derivative at $0$ of the left side is at least that of the right side. Both $\lambda(sa)$ and $\rho(s)\le1$ have a maximum at $s=0$, so their first derivatives vanish there, and $Z_N''(0)\ge N\tau\lambda''+\rho''(0)$.
\end{proof}

Now we write $Z_N$ as a sum over histories. In contrast to Section~\ref{sec:bad} we use the labels and not the angles. In the basis $\delta_n$ the vector $\varphi_0$ has nonnegative coefficients $\varphi_0(n)$: the entries of $T(0)$ are nonnegative, so the vector of the moduli is also an eigenvector for $\lambda_0$, this eigenvalue is simple, and the coefficient at $n=0$ is positive by the proof of Lemma~\ref{lem:matrix}(c). We extend $\kappa$ and $\varphi_0$ to all integers with the period $2Q$ in every coordinate. Since $\kappa(Q)=\kappa(-Q)=0$, the formulas for $W_p^s$ hold for labels in $\Z/2Q\Z$ as well, and a sequence of labels that starts in $I^{\cE}$ and leaves it has a factor zero.

A \emph{letter} is a square $p$ that is either \emph{idle}, with the weight $\frac1{50}$ and the jump $r=0$, or \emph{active} with two bits in $\{0,1\}$, with the weight $\frac{49}{200}$ and the jump $r=(\text{sum of the bits})-1$. Then
\[
T_p(sa_p)=\sum(\text{weight})\,e^{isra_p}\,W_p^r ,
\]
with the sum over the five letters for $p$, because $\frac1{50}+2\cdot\frac{49}{200}=\frac{51}{100}$. A \emph{history} now consists of a label $n_1\in I^{\cE}$ and, for each interval $t=1,\dots,N$, of a finite sequence of letters. Let $r_t(p)$ be the sum of the jumps of the letters for $p$ in the interval $t$. At the beginning of the interval $t$ the label is
\begin{equation}\label{eq:start}
n_t=n_1+\partial(r_1+\dots+r_{t-1}),\qquad1\le t\le N+1,
\end{equation}
and every letter changes it by $r\,\partial p$. We expand the $N$ factors $e^{\tau T(sa)}$ into power series and get
\[
Z_N(s)=\sum_{\text{histories}}\mathbf w\,e^{isX_0},\qquad X_0=\sum_{t=1}^N\sum_pa_p\,r_t(p).
\]
The weight $\mathbf w\ge0$ of a history is the product of $e^{-N\tau\lambda_0}\varphi_0(n_1)\varphi_0(n_{N+1})$, of $\tau^m/m!$ for every interval with $m$ letters, of the weights of the letters, and of $\kappa(n_e)\kappa(n_e+r\,\partial p_e)$ for every letter and every $e\in p$, where $n$ is the label just before the letter. Since $Z_N(0)=1$, these weights are a probability distribution. We write $\E$ for its mean. The number of letters has finite moments, so we may differentiate twice:
\begin{equation}\label{eq:variance}
-Z_N''(0)=\E X_0^2 .
\end{equation}

\begin{lemma}\label{lem:variance}
If $0<\ell\le\frac1{250}$ and $N\ge1/\ell$, then $\E X_0^2\ge3\cdot10^{-6}\,NL^3$.
\end{lemma}

This lemma is proved in the next two sections.

\begin{proof}[Proof of Theorem~\ref{thm:response}]
We have seen that $D(sA)$ is smooth and that its first derivative at $0$ is zero. By~\eqref{eq:variance} and Lemmas~\ref{lem:second} and~\ref{lem:variance}, $3\cdot10^{-6}NL^3\le-N\tau\lambda''+C_0$ for all large $N$. We divide by $N\tau$ and let $N\to\infty$ with $L$, $k$ and $z$ fixed. Together with~\eqref{eq:oneframe} this gives~\eqref{eq:response} with $c=3\cdot10^{-16}$.
\end{proof}

\section{Fractions and marked places}\label{sec:marks}

\subsection*{The numbers of moves as variables}
The \emph{word} of a history is the list of its letters without the bits. We fix it for a moment. A \emph{slot} is a pair $(p,t)$ of a square and an interval. Let $h$ be the number of active letters for $p$ in the interval $t$. They have $2h$ bits, and $r_t(p)$ is the sum of these bits minus $h$. So the number of ways to have $r_t(p)=r$ is $4^h\bin_h(r)$ with
\[
\bin_h(r)=4^{-h}\binom{2h}{h+r}\ \text{ if }|r|\le h,\qquad\bin_h(r)=0\ \text{ if }|r|>h .
\]
We produce the bits from $r_t(p)$ as follows. For each slot we choose one of the $(2h)!$ orders of its bits, each with the weight $1/(2h)!$. In this order the first $h+r$ bits are $1$ and the others are $0$. Every set of $h+r$ bits comes from $(h+r)!\,(h-r)!$ orders. So with the factor $4^h\bin_h(r)$ every choice of the bits gets the total weight $1$, as before. The factors $\kappa$ and the end factors depend on the orders only through the bits. So this gives the old distribution of the histories. For $r<-h$ let all bits be $0$, and for $r>h$ let all bits be $1$. We use the same order for all $r$. This has the following consequence.
\begin{itemize}
\item[(M)] Fix the word and the orders. At every moment of the interval $t$, the sum of the jumps that the slot $(p,t)$ has made so far changes by $0$ or $1$ if $r_t(p)$ increases by~$1$.
\end{itemize}
Every $e\in\cE$ lies in exactly four squares. Let $\kappa_{e,t}$ be the product of all factors $\kappa$ that belong to the register $e$ and to the letters of the interval $t$. For a fixed word and fixed orders, it is a function of five integers, the label $n_t(e)$ and the four numbers $r_t(p)$ with $e\in p$. So the data are now the word, the orders, the label $n_1$ and arbitrary integers $r_t(p)$, and their weight is
\begin{equation}\label{eq:product}
\text{const}\cdot\varphi_0(n_1)\,\varphi_0(n_{N+1})\prod_{(p,t)}\bin_h\bigl(r_t(p)\bigr)\prod_{(e,t)}\kappa_{e,t}\bigl(n_t(e),(r_t(p))_{p\ni e}\bigr),
\end{equation}
where the constant depends only on the word. We call the slots $(p,t)$ and the pairs $(e,t)$ \emph{places}. There are $6NL^3$ of them. To a place $\mu$ belongs one factor $f_\mu(q_\mu)\in[0,1]$ in~\eqref{eq:product}, where $q_\mu\in\Z^{\nu}$ with $\nu=1$ or $\nu=5$ is the vector of its arguments.

\subsection*{Fractions}
Consider the graph with the nodes $(c,t)$, $c\in\Lambda$, $0\le t\le N$, where $c$ stands for a cube. The \emph{vertical} edge $(c,t)$, $1\le t\le N$, joins $(c,t-1)$ and $(c,t)$. The \emph{horizontal} edge $(p,t)$, $1\le t\le N-1$, joins $(c,t)$ and $(c',t)$ for the two cubes $c,c'$ that contain $p$. A real function $\sigma$ on the edges has values $v_t(c)$ on the vertical and $y_t(p)$ on the horizontal edges. We put $y_0=y_N=0$ and
\[
R_t(\sigma)=d^*v_t+y_t-y_{t-1}\in\R^{\cP},\qquad1\le t\le N .
\]
Since $\partial d^*=0$, we have $\partial\bigl(R_1(\sigma)+\dots+R_{t-1}(\sigma)\bigr)=\partial y_{t-1}$. If $\sigma$ has integer values and every $r_t$ is replaced by $r_t+R_t(\sigma)$, then by~\eqref{eq:start}
\begin{equation}\label{eq:startshift}
n_t\text{ is replaced by }n_t+\partial y_{t-1},\qquad n_1\text{ and }n_{N+1}\text{ do not change.}
\end{equation}

From now on let $\sigma$ be random: its values are independent of each other and of the history, and uniformly distributed in $[-\frac12,\frac12)$. For a place $\mu$ let $Y_\mu\in\R^{\nu}$ be the vector that we get from $q_\mu$ if we replace $r_t(p)$ by $r_t(p)+R_t(\sigma)_p$ and $n_t(e)$ by $n_t(e)+(\partial y_{t-1})_e$. Every component changes by a sum of at most four values of $\sigma$ with signs. So $|Y_\mu-q_\mu|_\infty\le2$.

The \emph{support} of the slot $(p,t)$ consists of the four nodes $(c,t-1)$, $(c,t)$ for the two cubes $c$ that contain $p$. The support of $(e,t)$ consists of the eight nodes $(c,t-1)$, $(c,t)$ for the four cubes $c$ that contain $e$. In both cases $Y_\mu-q_\mu$ depends only on the values of $\sigma$ on edges with both ends in the support of $\mu$. Two cubes in one support are at most two steps apart.

\subsection*{Cores}
Let $\omega(u)=\cos^2(\pi u/2)$ for $|u|\le1$ and $\omega(u)=0$ for $|u|>1$. Then $\sum_{m\in\Z}\omega(u-m)=1$ for all real $u$. For a place $\mu$, $Y\in\R^{\nu}$ and $q\in\Z^{\nu}$ let
\[
F_\mu(Y)=\sum_{m\in\Z^{\nu}}\Bigl(\min_{|q'-m|_\infty\le2}f_\mu(q')\Bigr)\prod_{i=1}^{\nu}\omega(Y_i-m_i),\qquad f_\mu^-(q)=\min_{|q'-q|_\infty\le4}f_\mu(q') .
\]

\begin{lemma}\label{lem:core}
Let $|Y-q|_\infty\le2$. Then $f_\mu^-(q)\le F_\mu(Y)\le f_\mu(q)$, and for every $\Delta\in\R^{\nu}$
\[
\sqrt{F_\mu(Y+\Delta)\,F_\mu(Y-\Delta)}\ge F_\mu(Y)-80\,|\Delta|^2f_\mu(q),\qquad|\Delta|^2=\sum_i\Delta_i^2 .
\]
\end{lemma}

\begin{proof}
If $\prod_i\omega(Y_i-m_i)>0$, then $|m_i-q_i|<3$, so $|m-q|_\infty\le2$. So $q$ is one of the points $q'$ in the minimum for $m$, and all these points satisfy $|q'-q|_\infty\le4$. Since the products sum to $1$, the first claim follows.

For all real $u,v$ we have
\[
\sqrt{\omega(u+v)\,\omega(u-v)}\ge\omega(u)-\tfrac{\pi^2}4v^2 .
\]
For the proof let $\alpha=\frac{\pi u}2$, $\beta=\frac{\pi v}2$, and let $|u|<1$ and $|v|<1$, since otherwise the right side is not positive. We have $\cos(\alpha+\beta)\cos(\alpha-\beta)=\cos^2\alpha-\sin^2\beta$. If $|u\pm v|\le1$, this is the left side. If one of the numbers $|u\pm v|$ is larger than $1$, then $|\beta|>\frac\pi2-|\alpha|$, so $\sin^2\beta>\cos^2\alpha$ and the right side is negative. In both cases the claim follows from $\sin^2\beta\le\beta^2$.

Now we use the Cauchy--Schwarz inequality for the sum over $m$ that defines $F_\mu$, and we keep only those $m$ for which $\prod_i\omega(Y_i-m_i)>0$. There are at most $2^{\nu}\le32$ of them, and for these the minimum in the definition of $F_\mu$ is at most $f_\mu(q)$. If numbers $x_i,x_i'\in[0,1]$ satisfy $x_i'\ge x_i-\delta_i$ with $\delta_i\ge0$, then $\prod x_i'\ge\prod x_i-\sum\delta_i$. So the left side in the lemma is at least $F_\mu(Y)-32\cdot\frac{\pi^2}4|\Delta|^2f_\mu(q)$.
\end{proof}

\subsection*{Marks}
At every place we write $f_\mu(q_\mu)=F_\mu(Y_\mu)+\bigl(f_\mu(q_\mu)-F_\mu(Y_\mu)\bigr)$. Both summands are nonnegative. We multiply out the product~\eqref{eq:product}. The terms correspond to the sets $S$ of places at which we take the second summand. We call the places in $S$ \emph{marked} and add $S$ to the data. So the data consist of the word, the orders, $n_1$, all $r_t(p)$, $\sigma$ and $S$, and the weight is
\begin{equation}\label{eq:split}
\mathbf w=\text{const}\cdot\varphi_0(n_1)\,\varphi_0(n_{N+1})\prod_{\mu\notin S}F_\mu(Y_\mu)\prod_{\mu\in S}\bigl(f_\mu(q_\mu)-F_\mu(Y_\mu)\bigr).
\end{equation}
This is again a probability distribution. If we sum over $S$, we get back the old distribution of the history and, independent of it, the uniform distribution of $\sigma$. We write $\mathbb P$ and $\E$ for this distribution as well.

\begin{lemma}\label{lem:marks}
For every set $\mathcal M$ of places, $\mathbb P(\mathcal M\subseteq S)\le10^{-3|\mathcal M|}$.
\end{lemma}

\begin{proof}
We sum over the choices at the places outside $\mathcal M$. By Lemma~\ref{lem:core} the probability is at most the sum of the weights~\eqref{eq:product} in which $f_\mu(q_\mu)$ is replaced by $f_\mu(q_\mu)-f_\mu^-(q_\mu)$ for all $\mu\in\mathcal M$. We estimate these differences by slightly changed weights of the letters.

\emph{Slots.} Let $\beta=10^{-4}$. For all $h\ge0$ and $r\in\Z$ we have
\begin{equation}\label{eq:slotloss}
\bin_h(r)-\min_{|r'-r|\le4}\bin_h(r')\le\bin_h(r)\Bigl(0.00081+\bigl(\tfrac{10}9\bigr)^{\tau/2}\bigl(\tfrac9{10}\bigr)^h+e^{\beta r-50}+e^{-\beta r-50}\Bigr).
\end{equation}
If $h<\tau/2$, then the second term in the bracket is larger than $1$. If $|r|>5\cdot10^5$, then the third or the fourth is. In the remaining case the minimum is the value at distance $|r|+4$ from $0$, and for $0\le j<h$
\[
\frac{\bin_h(j+1)}{\bin_h(j)}=\frac{h-j}{h+j+1}\ge1-\frac{2j+1}h .
\]
We need four such steps with $j\le5\cdot10^5+3$. Together they lose at most the fraction $4\cdot(10^6+7)/(\tau/2)<0.00081$.

\emph{Registers.} Let $\delta=2\cdot10^{-12}$, and let $\kappa_i$, $i=1,2,\dots$, be the factors of $\kappa_{e,t}$. If the five arguments of $\kappa_{e,t}$ change by at most $4$, then by (M) every label of $e$ in the interval $t$ changes by at most $4+4\cdot4=20$. Since $|\kappa'|\le\frac\pi{2Q}$, every factor decreases by at most $10\pi/Q$. All factors are in $[0,1]$. We replace the original factors one after the other by their minima with the changed ones. The product of these minima is at most the changed product. So
\[
\kappa_{e,t}-\kappa_{e,t}^-\le\frac{10\pi}Q\sum_i\prod_{i'\ne i}\kappa_{i'}\le\frac{10\pi}{Q\delta}\prod_i(\kappa_i+\delta)\le1.6\cdot10^{-4}\prod_i(\kappa_i+\delta).
\]

We insert these two bounds and multiply out the brackets in~\eqref{eq:slotloss}. For every slot in $\mathcal M$ we take one of the four terms. If it is the second, we call the slot \emph{low}, and if it is the third or fourth, we call it \emph{tilted}. For each choice the remaining sum is a sum over histories with changed weights:
\begin{itemize}
\item for low slots, every active letter has the additional factor $\frac9{10}$;
\item for tilted slots, every letter with the jump $r$ has the additional factor $e^{\beta r}$, or for every letter it is $e^{-\beta r}$;
\item for pairs $(e,t)\in\mathcal M$, all factors $\kappa$ of $e$ in the interval $t$ are replaced by $\kappa+\delta$.
\end{itemize}
The fractions $\sigma$ do not occur any more, and the sum over the orders and over all $r_t(p)$ is the old sum over the bits. So the changed weights have the sum
\[
e^{-N\tau\lambda_0}\ip{\varphi_0}{e^{\tau T_N'}\cdots e^{\tau T_1'}\varphi_0}
\]
with a real matrix $T_t'$ for every interval, where the labels are read modulo $2Q$. We claim: if the interval $t$ has $m_1$ low slots, $m_2$ tilted slots and $m_3$ changed registers, then for every real unit vector $\varphi$
\begin{equation}\label{eq:changed}
\ip\varphi{T_t'\varphi}\le\lambda_0-\tfrac1{16}m_1+2.5\cdot10^{-9}m_2+8\cdot10^{-11}m_3 .
\end{equation}
First we change only the low slots. By the Cauchy--Schwarz inequality, $\ip\varphi{W_p^{\pm1}\varphi}\le\ip\varphi{W_p^0\varphi}$, and $W_p^0=K_p^2$. So for a low slot the quadratic form of its square is at most $\frac1{50}+\frac9{10}\cdot\frac{49}{50}=0.902$ times that of $K_p^2$, and Lemma~\ref{lem:flat} with $a=0$ gives the bound $\lambda_0-\frac1{16}m_1$. A tilted slot has $e^{\pm\beta}W_p^1+e^{\mp\beta}W_p^{-1}$ in place of $W_p^1+W_p^{-1}$. Since $W_p^{-1}$ is the transpose of $W_p^1$, this changes the quadratic form by
\[
\tfrac{49}{200}\bigl(e^\beta+e^{-\beta}-2\bigr)\ip\varphi{W_p^1\varphi}\le2.5\cdot10^{-9} .
\]
Finally, the operators $W_p^r$ with changed factors still map different $\delta_n$ to multiples of different $\delta_{n'}$. The coefficients are products of eight factors, and they change by at most $(1+\delta)^8-1\le9\delta$. The weights of the letters for one square, with their additional factors, add up to at most $e^\beta$. So every square that contains a changed register adds at most $9\delta e^\beta\le10\delta$, and there are at most $4m_3$ such squares. This proves~\eqref{eq:changed}.

For a real matrix $T'$ with $\ip\varphi{T'\varphi}\le\vartheta\|\varphi\|^2$ for all real $\varphi$, the derivative of $\|e^{uT'}\varphi\|^2$ in $u$ is at most $2\vartheta\|e^{uT'}\varphi\|^2$, and so $\|e^{\tau T'}\|\le e^{\tau\vartheta}$. Hence each choice has at most the sum of weights $\exp\bigl(-\frac\tau{16}m_1+25m_2+0.8\,m_3\bigr)$, where $m_1$, $m_2$ and $m_3$ now count over all intervals. Together with the constants in the two bounds, every slot in $\mathcal M$ contributes at most
\[
0.00081+\bigl(\tfrac{10}9\bigr)^{\tau/2}e^{-\tau/16}+2e^{-50+25}<10^{-3},
\]
since $\frac12\log\frac{10}9<0.053<\frac1{16}$, and every pair $(e,t)$ at most $1.6\cdot10^{-4}e^{0.8}<10^{-3}$.
\end{proof}

As in Lemma~\ref{lem:bad} there is no error that grows with the number of the other places, and no independence of the marks is claimed.

\section{The shift around the marked places}\label{sec:shift}

\subsection*{Connected sets of marked places}
We call two places neighbors if their supports have a common node. A cube has six faces and twelve edges. So a node lies in the supports of at most $2\cdot18=36$ places, and a place has fewer than $8\cdot36=288$ neighbors. For a set $S$ of places and $\mu\in S$ let $\rho_\mu(S)$ be the largest number of places in a path of different places of $S$ that starts at $\mu$ and goes from neighbor to neighbor. For $\mu\notin S$ let $\rho_\mu(S)=0$. If $S\subseteq S'$, then $\rho_\mu(S)\le\rho_\mu(S')$. There are at most $288^{j-1}$ such paths with $j$ places. So Lemma~\ref{lem:marks} gives $\mathbb P(\rho_\mu(S)\ge j)\le\frac1{288}(0.288)^j$ and
\begin{equation}\label{eq:rho}
\E\rho_\mu(S)^2=\sum_{j\ge1}(2j-1)\,\mathbb P\bigl(\rho_\mu(S)\ge j\bigr)\le\frac1{288}\cdot\frac{0.288\cdot1.288}{(0.712)^2}<\frac1{390} .
\end{equation}

\begin{lemma}\label{lem:direction}
Let $N\ge1/\ell$. For every set $S$ of places there is a real function $\sigma^*=\sigma^*(S)$ on the edges, with the values $v_t^*(c)$ and $y_t^*(p)$, such that
\begin{enumerate}
\item[(a)] $\sigma^*=0$ on every edge that has both ends in the support of one marked place;
\item[(b)] $R_t(\sigma^*)=d^*(\psi-u_t)$ and $\partial y_t^*=0$ for all $t$, where $u_t$ is a function on the cubes with $|u_t(c)|\le J_t(c,S):=4\max_\mu\rho_\mu(S)$. The maximum is over the $18$ places $\mu$ whose support contains both $(c,t-1)$ and $(c,t)$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $G_t(c)$ be a real function on the nodes with $G_0=G_N=0$, and put
\[
v_t=\psi-G_t+G_{t-1},\qquad y_t=d^*G_t .
\]
Then $R_t=d^*\psi$ and $\partial y_t=0$ for every such $G$. This is the freedom that we use.

We divide $S$ into its connected components with respect to the relation of being neighbors. For a component let $\mathcal N$ be the union of the supports of its places. Different components have disjoint sets $\mathcal N$. If $\mathcal N$ does not contain nodes of both levels $t=0$ and $t=N$, we choose a node $(c_0,t_0)\in\mathcal N$, in one of these two levels if possible, and put $G_t(c)=(t-t_0)\psi(c_0)$ for $(c,t)\in\mathcal N$. At all other nodes, and in all components that reach both levels, let $G=0$. Then $G_0=G_N=0$.

Consider an edge with both ends in the support of a place $\mu\in S$. Both ends are in the same set $\mathcal N$. If the edge is horizontal, then $G_t$ has the same value at both ends, so $y_t=0$ on it. If it is a vertical edge $(c,t)$, then $v_t(c)=\psi(c)-\psi(c_0)$ in the first case and $v_t(c)=\psi(c)$ in the second. In the first case there is a path of different places of $S$ from $\mu$ to a place whose support contains $(c_0,t_0)$. It has at most $\rho_\mu(S)$ places, the supports of consecutive places have a common node, and two cubes in one support are at most two steps apart. So~\eqref{eq:psi} gives $|v_t(c)|\le2\cdot2\rho_\mu(S)$. In the second case there are paths of different places of $S$ from $\mu$, which belongs to the interval $t$, to places of the first and of the last interval. Neighbors belong to the same interval or to consecutive ones. So $\rho_\mu(S)\ge t$ and $\rho_\mu(S)\ge N-t+1$, hence $N<2\rho_\mu(S)$ and $|v_t(c)|\le2/\ell\le2N\le4\rho_\mu(S)$.

We now replace $v_t(c)$ by $0$ on all these vertical edges and call the removed values $u_t(c)$. On the other vertical edges let $u_t(c)=0$. The result is $\sigma^*$. It satisfies (a), and $R_t(\sigma^*)=d^*\psi-d^*u_t$.
\end{proof}

Let $\Delta_\mu(S)$ be the vector of the changes of the components of $Y_\mu$ if $\sigma^*(S)$ is added to $\sigma$. For a slot $\mu=(p,t)$ it has the only component $R_t(\sigma^*)_p$, whose modulus is at most $2+|u_t(c)|+|u_t(c')|$ with the two cubes $c,c'$ that contain $p$. Let $\Xi_\mu(S)=3\bigl(4+J_t(c,S)^2+J_t(c',S)^2\bigr)$. For $\mu=(e,t)$ the component of $n_t(e)$ does not change, and we let $\Xi_\mu(S)$ be the sum of the four numbers $\Xi_{(p,t)}(S)$ with $e\in p$. Then
\[
|\Delta_\mu(S)|^2\le\Xi_\mu(S)\qquad\text{and}\qquad\Xi_\mu(S)\le\Xi_\mu(S')\ \text{ if }S\subseteq S'.
\]
By~\eqref{eq:rho} and since $\rho_\mu\le\rho_\mu^2$, we have $\E J_t(c,S)\le4\cdot\frac{18}{390}<\frac15$ and $\E J_t(c,S)^2\le16\cdot\frac{18}{390}<\frac34$. There are $3NL^3$ slots, every cube has six faces, and every square has four edges. So
\begin{equation}\label{eq:cost}
\E\sum_\mu\Xi_\mu(S)\le5\cdot3\,\bigl(4\cdot3+6\cdot\tfrac34\bigr)NL^3\le250\,NL^3 .
\end{equation}

\subsection*{The shifted distribution}
Let
\begin{align*}
X&=X_0+\sum_{t,p}a_pR_t(\sigma)_p=X_0+\sum_{t,c}(da)_c\,v_t(c),\\
\dot X_S&=\sum_{t,p}a_pR_t\bigl(\sigma^*(S)\bigr)_p=\sum_{t,c}(da)_c\bigl(\psi(c)-u_t(c)\bigr).
\end{align*}
The $y_t$ do not contribute, because $\sum_t(y_t-y_{t-1})=0$. By~\eqref{eq:da}, \eqref{eq:psi} and Lemma~\ref{lem:direction},
\begin{equation}\label{eq:drift}
\E\dot X_S\ge\tfrac23NL^3-2\ell\,\E\sum_{t,c}J_t(c,S)\ge\bigl(\tfrac23-\tfrac25\ell\bigr)NL^3\ge\tfrac12NL^3 .
\end{equation}

For real $\varepsilon$ we define a map $\Theta_\varepsilon$ on the data. It keeps the word, the orders, $n_1$ and $S$. It replaces $\sigma$ by $\sigma+\varepsilon\sigma^*(S)-m$, where $m$ is the integer function on the edges for which the new values are in $[-\frac12,\frac12)$, and it replaces $r_t$ by $r_t+R_t(m)$. The map $\Theta_{-\varepsilon}$ is its inverse. It preserves the product of the counting measure and the Lebesgue measure, because it is a translation modulo $1$ in $\sigma$ and, for given $\sigma$, a translation in the integers $r_t(p)$. By~\eqref{eq:startshift} and Lemma~\ref{lem:direction} it has the following properties.
\begin{itemize}
\item $Y_\mu$ changes to $Y_\mu+\varepsilon\Delta_\mu(S)$, because the integer function $m$ cancels.
\item $n_1$ and $n_{N+1}$ do not change.
\item If $\mu\in S$, then $\sigma^*(S)=0$ and $m=0$ on all edges with both ends in the support of $\mu$. So neither $q_\mu$ nor $Y_\mu$ changes.
\item $X$ changes to $X+\varepsilon\dot X_S$.
\end{itemize}

\begin{proof}[Proof of Lemma~\ref{lem:variance}]
Let $\varepsilon>0$, let $\mathbf w$ be the weight~\eqref{eq:split} as a function of the data, and $\mathbf w_\pm=\mathbf w\circ\Theta_{\pm\varepsilon}$. We write $\int$ for the sum and integral over all data. Then $\int\mathbf w_\pm=\int\mathbf w=1$. In $\sqrt{\mathbf w_+\mathbf w_-}$ the factors of the marked places and the end factors are the same as in $\mathbf w$. At the other places we use Lemma~\ref{lem:core} with $\Delta=\varepsilon\Delta_\mu(S)$. If numbers $x_\mu\ge0$ satisfy $x_\mu\ge F_\mu-\delta_\mu$ with $F_\mu,\delta_\mu\ge0$, then $\prod_\mu x_\mu\ge\prod_\mu F_\mu-\sum_\mu\delta_\mu\prod_{\mu'\ne\mu}F_{\mu'}$, as one sees by replacing the factors $F_\mu$ one after the other by $\min\{x_\mu,F_\mu\}$. Hence
\[
\sqrt{\mathbf w_+\mathbf w_-}\ge\mathbf w-80\,\varepsilon^2\sum_{\mu\notin S}\Xi_\mu(S)\,\mathbf w^{[\mu]} ,
\]
where $\mathbf w^{[\mu]}$ is $\mathbf w$ with $f_\mu(q_\mu)$ in place of $F_\mu(Y_\mu)$. This is the sum of the weights for $S$ and for $S\cup\{\mu\}$, with the other data unchanged. In the second one we use $\Xi_\mu(S)\le\Xi_\mu(S\cup\{\mu\})$. Every pair of a set $S'$ and a place $\mu\in S'$ occurs exactly once as $S'=S\cup\{\mu\}$. So the integral of the sum over $\mu$ is at most $\E\sum_\mu\Xi_\mu(S)$, and by~\eqref{eq:cost}
\[
\int\bigl(\sqrt{\mathbf w_+}-\sqrt{\mathbf w_-}\bigr)^2=2-2\int\sqrt{\mathbf w_+\mathbf w_-}\le160\,\varepsilon^2\cdot250\,NL^3=40000\,\varepsilon^2NL^3 .
\]

The substitution $\Theta_{\mp\varepsilon}$ gives $\int X\,\mathbf w_\pm=\E\bigl[X\mp\varepsilon\dot X_S\bigr]$ and $\int X^2\,\mathbf w_\pm=\E\bigl[(X\mp\varepsilon\dot X_S)^2\bigr]$. So by the Cauchy--Schwarz inequality and $(\sqrt{\mathbf w_+}+\sqrt{\mathbf w_-})^2\le2(\mathbf w_++\mathbf w_-)$
\begin{align*}
\bigl(2\varepsilon\,\E\dot X_S\bigr)^2&=\Bigl(\int X\,(\mathbf w_--\mathbf w_+)\Bigr)^2
\le\int\bigl(\sqrt{\mathbf w_+}-\sqrt{\mathbf w_-}\bigr)^2\int X^2\bigl(\sqrt{\mathbf w_+}+\sqrt{\mathbf w_-}\bigr)^2\\
&\le40000\,\varepsilon^2NL^3\cdot4\bigl(\E X^2+\varepsilon^2\,\E\dot X_S^2\bigr).
\end{align*}
We divide by $\varepsilon^2$ and let $\varepsilon\to0$ with $L$, $k$, $z$ and $N$ fixed. There are only finitely many sets $S$, so $\E\dot X_S^2$ is finite. With~\eqref{eq:drift} we get $\E X^2\ge NL^3/160000$.

Finally, the numbers $v_t(c)$ are independent of the history and of each other, with mean $0$ and variance $\frac1{12}$. So by~\eqref{eq:da}
\[
\E X^2=\E X_0^2+\frac N{12}\sum_c(da)_c^2\le\E X_0^2+\tfrac16\ell^2NL^3 .
\]
Since $\ell\le\frac1{250}$, we obtain $\E X_0^2\ge(6.25-2.67)\cdot10^{-6}\,NL^3$.
\end{proof}

The bound in Lemma~\ref{lem:variance} uses arbitrarily many intervals for a fixed cube. For a fixed $N$ and $\ell\to0$ a connected set of marked places could reach from the first to the last interval, and the shift could not be led around it at a small cost.

\section{Formal verification and provenance}\label{sec:provenance}

\subsection*{Lean}
All results of Sections~\ref{sec:model} and~\ref{sec:results} have been proved formally in Lean~4 (version 4.35.0) with Mathlib. The names are as follows.
\begin{itemize}
\item Theorem~\ref{thm:periodic} is \texttt{ChargeGapMeissner.periodic}.
\item Theorem~\ref{thm:ball} is \texttt{ChargeGapMeissner.ball\_in\_vacuum}.
\item The bound $C'/R$ in Corollary~\ref{cor:bulk} is \texttt{ChargeGapBulk.mean\_square\_flux}.
\item The limit in Corollary~\ref{cor:bulk} is \texttt{ChargeGapBulk.bulk\_field\_vanishes}.
\item Theorem~\ref{thm:response} is \texttt{ChargeGapResponse.transverse\_curvature}.
\item Corollary~\ref{cor:limits}(a) and~(b) are \texttt{ChargeGapResponse.gap\_and\_iterated\_response}, and~(c) is \texttt{ChargeGapResponse.waves\_exist}.
\item Proposition~\ref{prop:model} is \texttt{ChargeGapMeissner.electronic\_terms}, which contains (a), (b) and (c), and \texttt{ChargeGapMeissner.cubic\_rule}, which is (d).
\end{itemize}
The statements have no further hypotheses, and the proofs use no axioms besides \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.

The formal statements differ from those in this paper in the following points. The creation and annihilation operators are explicit matrices in the occupation basis, and \texttt{electronic\_terms} also contains a proof of their anticommutation relations and of the formula for the number of electrons. Proposition~\ref{prop:model} is stated there for finite subsets of an arbitrary abelian group with three nonzero steps. The energy $E(A)$ is defined as an infimum over unit vectors, and its attainment is part of the theorems. The formal version of Theorem~\ref{thm:ball} also says that the integrands in~\eqref{eq:trial} are continuous. In the formal version of Corollary~\ref{cor:limits} the lower limits are taken along filters, with values in the extended real numbers, and \texttt{waves\_exist} says that these filters are nontrivial, which is the last sentence of~(c).

The formal proof follows the same route with some changes. It uses a power of the matrix $1+T(a)/m$ with a large integer $m$ in place of $e^{4000T(a)}$, and an induction on the number of letters in place of the expansion into paths. The formal proof of Theorem~\ref{thm:response} has the plan of Sections~\ref{sec:waves}--\ref{sec:shift}, with these main differences. It works with all $48$ frames at once and shifts the moves of one of them. It uses powers of a matrix in place of the exponentials. The fractions $\sigma$ take finitely many equidistant values, and the shift is one step of this grid, which is chosen fine enough in place of the limit $\varepsilon\to0$. The formal statement only says that constants exist, and the formal proof has $\ell_0=10^{-6}$ and $c=\frac14\cdot10^{-21}$. The larger values $\ell_0=\frac1{250}$ and $c=3\cdot10^{-16}$ of this paper have not been formalized. The following have not been formalized either: the number of orbitals per site, formula~\eqref{eq:dipole} and its interpretation as a dipole field, the comparison with the theorem in~\cite{TW21}, the relation of Theorem~\ref{thm:response} to the criterion in~\cite{SWZ93}, and everything in the introduction and under ``Limits of the result'' that goes beyond the theorems.

The files \texttt{ChargeGapMeissner.lean}, \texttt{ChargeGapBulk.lean} and \texttt{ChargeGapResponse.lean} each have a statement file of the same name in the folder \texttt{Challenge}. They are available at \url{https://github.com/cozuya/coldharvest-lean-proofs}. This paper refers to commit \href{https://github.com/cozuya/coldharvest-lean-proofs/tree/94554c4a962879b061649613d4b8f0f072de864e}{\texttt{94554c4a9628}}.

\subsection*{Use of AI}
The question, the model, the theorems and the proofs were produced by AI systems, as follows.
\begin{itemize}
\item \mbox{GPT-6.3} Astra (OpenAI) was shown summaries of recent preprints and was asked where one of them meets an old question in another field. It asked the question of this paper. The question grew out of~\cite{Nun26}, which is about communication networks and only gave the idea. GPT-6.3 Astra also gave a precise version, which asks on periodic cubes for a positive limit of the static transverse response kernel for long waves, and it guessed that the expulsion of a field forces the cost of some fixed charge to vanish. Version 1 of this paper answered the broad question and left the precise version open. Corollary~\ref{cor:limits} answers the precise version up to one point: it gives a positive lower limit, where the question asked for a positive limit. Whether the limit exists is open.
\item In a first try GPT-6.3 Astra and Claude Opus 5.6 (Anthropic) found weaker results, in which the field is made infinitely weak before the sample grows. In a second try GPT-6.3 Astra found the model and the theorems of version~1. Claude Opus 5.5 (Anthropic) and GPT-6.2 Sol (OpenAI) checked that proof in separate sessions.
\item GPT-6.3 Astra wrote the formal statement and a detailed proof for it, with a small change of the model that makes the proof finite, and \mbox{GPT-6.2} Sol criticized the statement. \mbox{GPT-6.3} Astra wrote the Lean proof. Claude Opus 5.6 wrote the statement of Corollary~\ref{cor:bulk}.
\item Before version 1 was posted, two AI systems that Chris Ozols had asked to look at the paper were shown its final draft and named the response to long transverse waves as a valuable next step.
\item GPT-6.3 Astra proved Theorem~\ref{thm:response} for the unchanged model. GPT-6.2 Sol checked that proof in a separate session. GPT-6.3 Astra wrote the formal statement and a detailed proof for it, \mbox{GPT-6.2} Sol criticized the statement, and GPT-6.3 Astra wrote the Lean proof.
\item GPT-6.3 Astra and Claude Opus 5.6 searched for earlier work, on the question, on the results of version~1 and on Theorem~\ref{thm:response}.
\item Claude Opus 5.6 wrote the text of both versions, and GPT-6.3 Astra and Claude Fable 5.2 checked the drafts.
\end{itemize}
Chris Ozols directed the work and submits the paper. No human authorship of the mathematics is claimed. To our knowledge, no human expert has checked the proofs.

\subsection*{Earlier work}
We found no earlier statement of Theorem~\ref{thm:periodic}, Theorem~\ref{thm:ball}, Corollary~\ref{cor:bulk}, Theorem~\ref{thm:response} or Corollary~\ref{cor:limits} in searches through January 2, 2027, but those searches were not exhaustive. That a state with gapped local charges can have a superconducting response was argued in~\cite{SDC21}, as described in the introduction. We know~\cite{FS82}, \cite{PWG96} and the paper~\cite{FM87} only from their abstracts, and we could not open~\cite{Ham50} and~\cite{CR51}. The publisher's copy of~\cite{SWZ93} could not be opened, and we follow the account in~\cite{Sca17}. The paper~\cite{FS82} treats the massless phase of four-dimensional $U(1)$ lattice gauge theory and may contain estimates that are related to Lemma~\ref{lem:variance}. Fr\"ohlich and Marchetti~\cite{FM87} outline a construction of magnetic monopoles in four-dimensional compact $U(1)$ lattice gauge theory, and their paper may contain estimates that are related to Lemma~\ref{lem:flux}. We would be glad to hear of any work that we missed.

\end{document}